\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=139mm,textheight=209mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,50,73}
\definecolor{sea}{RGB}{0,100,94}
\definecolor{clay}{RGB}{150,70,27}
\hypersetup{pdftitle={Smooth triple products and the Cartan class of a Lie algebra},pdfauthor={},pdfsubject={Lie groups and extremal dimension},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\al}{\mathfrak a}
\newcommand{\n}{\mathfrak n}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\la}{\lambda}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\ann}{\operatorname{Ann}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\om}{\omega_{\mathrm L}}
\newcommand{\sm}{S_{\max}}
\newcommand{\dR}{\mathrm d^{\mathrm R}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Smooth triple products and the\\[3pt] Cartan class of a Lie algebra\par}
\end{center}
\begin{abstract}
How large can three smooth submanifolds of a Lie group be if the product of three right quotients, one from each submanifold, can equal the identity only trivially?
For a real Lie group of dimension $d>0$, let $2K$ be the largest rank of $\la([\,\cdot\,,\,\cdot\,])$ on $\ker\la$ as $\la$ varies over nonzero real covectors of its Lie algebra.
We prove that the maximum dimension sum is
\[
             d+\max\{0,K-1\}.
\]
It is attained in every identity neighbourhood.
The construction uses a Pfaff normal form. For the converse we allow a parameter shared cyclically by the three quotients. Fixing three transported covectors produces a new family in a group of smaller dimension. Fixing just two rules out a limiting equality case when the generic coadjoint orbit is tangent to the radial direction.

We determine all dimension triples attaining the maximum and give a quadratic separation estimate for the local examples. For nonabelian reductive Lie algebras the Lie exponent of Blasiak, Cohn, Grochow, Pratt and Umans equals $3r/(r-1)$ in Cartan dimension $r\ge2$ and is infinite for $r=1$. We also determine the stable dimension under direct powers. These conclusions concern smooth dimensions. No transfer to a bound for the exponent of matrix multiplication is assumed.
\end{abstract}
\newpage
\tableofcontents

\section{The dimension problem}\label{s:intro}

Let $G$ be a real Lie group of dimension $d>0$. For a nonempty subset $X$ put
\[
                    Q(X)=\{xy^{-1}:x,y\in X\}.
\]
Three subsets $X_1,X_2,X_3$ have the \emph{triple product property}, abbreviated TPP, if
\begin{equation}\label{eq:tpp}
       q_1q_2q_3=1,\quad q_i\in Q(X_i)
       \quad\Longrightarrow\quad q_1=q_2=q_3=1 .
\end{equation}
We study smooth embedded submanifolds, allowing singletons. Define
\[
     S(X_1,X_2,X_3)=\sum_{i=1}^3\dim X_i,\qquad
     \sm(G)=\max_{\mathrm{TPP}} S(X_1,X_2,X_3).
\]
The maximum exists since $S$ is an integer between $0$ and $3d$, and the triple consisting of $G$ and two singletons gives $S=d$. Smooth means $C^\infty$. For a submanifold with several components we may take an open chart of maximal dimension. All upper bounds hold for immersed patches by restriction to embedded pieces. Allowing boundary does not affect the maximum, since one can pass to interior charts.

Cohn and Umans introduced triple products into the group-theoretic study of matrix multiplication \cite{cu}. Their construction in the real Heisenberg group is a basic example in which $S$ can exceed $d$. A central question in extending such examples is which part of the noncommutativity pays for the excess. For $u,v$ in the real Lie algebra $\g$ set
\begin{equation}\label{eq:kp}
 \begin{split}
 B_\la(u,v)&=\la([u,v]),\qquad \la\in\g^*,\\
 2P&=\max_{\la}\rank B_\la,\qquad
 2K=\max_{\la\ne0}\rank(B_\la|_{\ker\la}).
 \end{split}
\end{equation}
Restriction here is in both entries. All dimensions and ranks of linear maps in the paper are real unless specified otherwise.

\begin{theorem}[Maximum dimension]\label{th:main}
For every positive-dimensional real Lie group,
\begin{equation}\label{eq:main}
                        \boxed{\sm(G)=d+(K-1)_+,}
\end{equation}
where $x_+=\max(x,0)$. The maximum can be attained by embedded open discs in any prescribed neighbourhood of the identity.
\end{theorem}

The coadjoint orbit of $\la$ has dimension $\rank B_\la$. Restriction to $\ker\la$ can lose a pair of directions. The loss affects the answer for groups as elementary as the direct product of three copies of the orientation-preserving affine group of the line. Its dimension is six and $P=3$, but $K=2$. The true maximum is seven. The estimate obtained by using the full bracket rank would allow eight.

\begin{corollary}[All optimal formats]\label{th:format}
If $K\ge2$, the triples of dimensions at the maximum are exactly
\begin{equation}\label{eq:format}
             (K+a_1,K+a_2,K+a_3),\qquad
             a_i\in\mathbb Z_{\ge0},\quad \sum_i a_i=d-1-2K .
\end{equation}
If $K\le1$, every ordered triple of nonnegative integers summing to $d$ occurs.
\end{corollary}

The distinction between $\g$ and $G$ matters in this problem. A subgroup construction can be sensitive to global topology. The smooth maximum depends only on the local Lie algebra. In particular it is unchanged by passing to a covering group, to a different group of components with the same identity component, or to another real form of a fixed complex Lie algebra in the sense of Section~\ref{s:powers}.

\subsection{Dimension exponents}

Write $r$ for the dimension of a Cartan subalgebra of $\g$, with the convention that in a real Lie algebra this is its real dimension. In particular $\SL(n,\C)$ viewed as a real Lie group has $r=2(n-1)$. Following \cite[Definition 4.1]{bcgpu}, define
\begin{equation}\label{eq:lieexp}
 \om(G)=\inf\frac{r}{S/3-(d-r)/2},
\end{equation}
over smooth TPP triples with strictly positive denominator. The infimum of the empty set is $+\infty$. A different quantity, the dimension pseudo-exponent of \cite[Definition 6.1]{cu}, is $3d/\sm(G)$. These quantities have different limits on classical families.

\begin{theorem}[Reductive groups]\label{th:red}
Suppose $\g$ is reductive and nonabelian. Then
\[
       \sm(G)=\frac{3d-r}{2}-1,\qquad
       \om(G)=
       \begin{cases}
           +\infty & r=1,\\
           3r/(r-1)& r\ge2 .
       \end{cases}
\]
For abelian $\g$, the maximum is $d$ and the Lie exponent is $3$.
\end{theorem}

For example, the Lie exponent of $\SL(n,\R)$ is finite for every $n\ge3$ and equals $3(n-1)/(n-2)$. The infimum over nonabelian reductive groups is $3$. On the other hand the pseudo-exponents of $\SU(n)$ approach $2$. We will exhibit centerless solvable groups with \emph{Lie} exponents tending to $2$ as well.

\subsection{Context and interpretation}

The finite group framework \cite{cu,cksu} asks for product configurations together with control of dimensions of representations. Blasiak, Cohn, Grochow, Pratt and Umans \cite[\S\S4--5]{bcgpu} proposed the particular normalization \eqref{eq:lieexp} by analogy with finite groups of Lie type. They obtained constructions including direct powers of special linear groups, and asked about the finiteness of the exponent on individual special linear groups and its possible approach to two. Their definition includes arbitrary smooth submanifolds. The distinction from subgroup triples is essential in the proof of the upper bound.

Theorem~\ref{th:red} gives a uniform obstruction in the reductive case even when the rank grows. For the unrestricted definition, the Heisenberg example already supplies the right dimension growth once the Cartan dimension of a nilpotent algebra is used. The centerless examples show that simply removing the center does not restore the reductive obstruction. We revisit the relation to Question 4.2 of \cite{bcgpu} in Section~\ref{s:examples}.

The later theory of finite algorithms from infinite groups \cite[Theorem A]{finite} requires control of separating functions and representations. Our estimates use neither their existence nor bounds on their degrees. In particular, no statement about the complexity of multiplying two matrices follows just from substituting the dimensions of our examples into \eqref{eq:lieexp}.

On the Lie-theoretic side, the two ranks in \eqref{eq:kp} are classical. They record the index of the algebra and the maximal class of an invariant Pfaff equation. We use the relation between Cartan class and coadjoint orbit dimension studied in \cite{goze,gozeremm}. The point here is an extremal interpretation of these ranks in terms of three independently varying submanifolds.

\subsection{Why a descent is necessary}

Fix three points, one in each submanifold. Translate their tangent spaces to the identity by right multiplication. If the three planes span $\g$ and $S>d$, the submersion theorem gives a nontrivial collision. Thus there must be a nonzero covector annihilating all three. A tempting next step is to assume that this covector is fixed as the points move. Under that assumption the three planes are isotropic for its bracket form, and an elementary reduction is available. A covector chosen at one triple of points need not annihilate the tangents at other triples.

We instead take the space of all triples with a choice of a common annihilator. For right-translated velocity $u_i$, holding $\la\circ\Ad_{x_i}$ fixed imposes
\[
                       \dot\la=-B_\la(u_i,-).
\]
Three such equations make the velocities agree modulo a radical. Extra information from differentiating the annihilator condition makes their \emph{differences} lie in a smaller Lie algebra. This algebra varies, but a common translation puts the system into one fixed subgroup. Variation of the covector then becomes a parameter shared by the three factors. The cyclic placement of that parameter allows one to cancel the common translations exactly.

The proof has two upper bounds. The first, from induction, uses $P$. In the only possible exceptional case the induction returns a full-dimensional family in an abelian group. At this stage the freedom to keep just two of the three transported covectors constant creates a collision. The scaling direction of $\la$ guarantees that this freedom exists when $K<P$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
bx/.style={draw=ink!65,fill=ink!3,rounded corners=2pt,align=center,inner sep=6pt},
arr/.style={->,thick,sea}]
\node[bx] (a) at (0,0) {Tangent planes with\\a common annihilator};
\node[bx] (b) at (6.4,0) {Three fixed momenta\\and a shared base};
\node[bx] (c) at (6.4,-2.2) {Lower-dimensional group\\with $P'\le P-k$};
\node[bx] (d) at (0,-2.2) {Bound using $P$\\and equality analysis};
\node[bx] (e) at (0,-4.4) {Two fixed momenta\\exclude radial equality};
\node[bx] (f) at (6.4,-4.4) {Bound using $K$};
\draw[arr] (a)--(b);
\draw[arr] (b)--(c);
\draw[arr] (c)--(d);
\draw[arr] (d)--(e);
\draw[arr] (e)--(f);
\end{tikzpicture}
\caption{The upper bound. Here $2k$ is the rank at the chosen covector. It need not be the maximum rank $2P$.}
\label{fig:map}
\end{figure}

\section{Bracket rank and the radial direction}\label{s:rank}

\subsection{Two ranks of an alternating form}

We use the following elementary facts throughout. Write
\[
      R_\la=\rad B_\la=\{u\in\g:\la([u,\g])=0\}.
\]
The coadjoint action has stabilizer algebra $R_\la$ \cite{kirillov}. In particular it is a Lie subalgebra. Directly, the Jacobi identity expresses $\la([[u,v],w])$ as a difference of two terms that vanish if $u,v\in R_\la$. The Lie algebra index is $\ind\g=\min_\la\dim R_\la=d-2P$, in the notation of the index literature \cite{derg,pan}. Call $\la$ \emph{regular} if $\dim R_\la=\ind\g$.

\begin{lemma}\label{lem:radial}
Let $\la\ne0$ and $\rank B_\la=2k$. Then
\[
 \rank(B_\la|_{\ker\la})=
 \begin{cases}
 2k&\la(R_\la)\ne0,\\
 2k-2&\la(R_\la)=0 .
 \end{cases}
\]
In the second case $k\ge1$. It occurs exactly when $\la$ is tangent at itself to its coadjoint orbit, identifying the tangent space of the ambient dual with $\g^*$.
\end{lemma}
\begin{proof}
The projection of $\ker\la$ onto the symplectic quotient $\g/R_\la$ is surjective if $\la(R_\la)\ne0$. Otherwise its image is a hyperplane. The symplectic orthogonal of a hyperplane is a line in the hyperplane, so restriction to that image has rank $2k-2$. The tangent space of the orbit is the image of $u\mapsto B_\la(u,-)$, since reversing the sign leaves the image unchanged. This image is precisely $\ann R_\la$.
\end{proof}

Consequently $K=P$ if some nonzero regular covector is nonzero on its radical. Otherwise $K=P-1$. In this latter case the radial direction is tangent at \emph{every} regular covector. In the first case there may still be individual regular covectors tangent to their orbits.

For a nonzero covector define
\[
  \mathrm{cl}(\la)=d-\dim(R_\la\cap\ker\la).
\]
This is the Cartan class of the invariant one-form, with the convention of \cite{gozeremm}. It can be even or odd. For the hyperplane distribution itself the relevant integer is the largest $j$ such that
\begin{equation}\label{eq:wedge}
                         \la\wedge B_\la^j\ne0 .
\end{equation}
Indeed evaluate on a vector where $\la$ is one and $2j$ vectors in its kernel. The largest such $j$ equals half the rank on the kernel. In either case of Lemma~\ref{lem:radial} one has
\[
  \mathrm{cl}(\la)=
  \begin{cases}2k+1&\la(R_\la)\ne0,\\2k&\la(R_\la)=0,\end{cases}
  \qquad
  K=\left\lfloor\frac{\max_{\la\ne0}\mathrm{cl}(\la)-1}{2}\right\rfloor.
\]
In particular $2K\le d-1$. Both $P$ and $K$ can be read off from polynomial nonvanishing, using the minors for $P$ and \eqref{eq:wedge} for $K$. There is a dense open set on which both maxima are reached. In fact a nonzero real polynomial cannot vanish on an open set, and two nonempty Zariski open subsets of real affine space intersect.

\begin{example}[Center and index]
If $\g$ has nonzero center, take a regular covector not vanishing on that center. This gives $K=P$. If instead $\g$ is Frobenius, meaning $\ind\g=0$, every regular covector has zero radical and $K=d/2-1$. See \cite{gern} for background on Frobenius Lie algebras. The latter case has no nonzero central element.
\end{example}

\subsection{A rank inequality for subalgebras}\label{s:rankdrop}

We will use a first-order perturbation at a possibly singular covector. The following special case of the stabilizer index inequality admits a direct proof.

\begin{lemma}\label{lem:drop}
Let $2k=\rank B_\la$ and let $\mathfrak l$ be a Lie subalgebra of $R_\la$. Write $2P_{\mathfrak l}$ for the maximum bracket rank of $\mathfrak l$. Then
\[
                          k+P_{\mathfrak l}\le P .
\]
In particular $R_\la$ is abelian at every regular covector.
\end{lemma}
\begin{proof}
Extend a functional of maximal bracket rank on $\mathfrak l$ to $\nu\in\g^*$. Choose a $2P_{\mathfrak l}$-plane $D_0\subset\mathfrak l$ on which $B_\nu$ is nondegenerate, and a complement $C_0$ to $R_\la$ in $\g$. On $C_0\oplus D_0$ the matrix of $B_{\la+t\nu}$ has the form
\[
         \begin{pmatrix}
             H+tA&tB\\ -tB^{\mathsf T}&tD
         \end{pmatrix},
\]
where $H$ and $D$ are invertible. The coefficient of $t^{2P_{\mathfrak l}}$ in its determinant is $\det H\det D$, as is seen by dividing the bottom rows by $t$ and evaluating at zero. This also covers zero-dimensional summands by the empty determinant convention. Thus the rank is at least $2k+2P_{\mathfrak l}$ for arbitrarily small nonzero $t$. If $k=P$ apply the conclusion to $\mathfrak l=R_\la$. Every functional of that algebra kills every bracket, which proves commutativity.
\end{proof}

\subsection{The elementary packing constraint}

A right translation of each $X_i$ by its own constant leaves $Q(X_i)$ unchanged. Inverting the product in \eqref{eq:tpp} and cyclically rotating it shows that all permutations preserve the TPP. The following pair argument is useful for checking candidate dimension vectors. Compare \cite[Proposition 4.3]{bcgpu}.

\begin{lemma}\label{lem:pack}
If $n_i=\dim X_i$, one has $n_i+n_j\le d$ for distinct indices. If the remaining dimension is positive then $n_i+n_j\le d-1$.
\end{lemma}
\begin{proof}
The map $(x,y)\mapsto x^{-1}y$ is injective on $X_i\times X_j$, since equality gives a product of two right quotients equal to one. A smooth injection has injective differential somewhere on every nonempty open set. Indeed, otherwise choose a point of maximal deficient rank in that set. Near the point the rank is constant and the constant rank theorem gives positive-dimensional fibres, a contradiction \cite{lee}. This proves the first inequality.

In case of equality take a point $(x_0,y_0)$ with invertible differential. The image of $(x,y)\mapsto x_0x^{-1}yy_0^{-1}$ contains an identity neighbourhood by the inverse function theorem. A positive-dimensional third patch has nontrivial quotients arbitrarily close to the identity. Taking their inverses in this image violates \eqref{eq:tpp}.
\end{proof}

If $S>d$ every $n_i$ is positive and
\begin{equation}\label{eq:minslot}
                     n_i\ge S-d+1 .
\end{equation}
This proves the necessity of the format in Corollary~\ref{th:format} once the value of $\sm(G)$ is known. It also gives $S\le\lfloor3(d-1)/2\rfloor$ whenever all three dimensions are positive.

\section{Local construction and separation}\label{s:local}

We give a quantitative version of the lower bound. All norms on finite-dimensional coordinate spaces in this section come from fixed inner products. For $g$ sufficiently near the identity, $\log g$ means the local inverse of the Lie exponential.

\begin{theorem}[Local realization]\label{th:local}
Suppose that $\la\ne0$ and $B_\la$ on $\ker\la$ has rank $2k$. Let $a_i\ge0$ be integers with $\sum a_i=d-1-2k$. There are smooth embeddings $F_i$ from neighbourhoods of zero in $\R^{k+a_i}$ into $G$, taking zero to the identity, and a constant $c_*>0$ such that
\begin{equation}\label{eq:quant}
   \left\|\log\left(\prod_{i=1}^3 F_i(x_i)F_i(y_i)^{-1}\right)\right\|
        \ge c_* \sum_{i=1}^3\|x_i-y_i\|^2 .
\end{equation}
The product is ordered by increasing $i$. Each embedding pulls back the right-invariant one-form determined by $\la$ to zero.
\end{theorem}

\subsection{The local model}

Let $R_g$ denote right multiplication by $g$. The right logarithmic differential of a smooth $G$-valued map $F$ is
\[
         \dR F(v)=(dR_{F^{-1}})_F\,dF(v).
\]
In a matrix group it is $(dF)F^{-1}$, a notation we also use intrinsically. The product and inverse rules are
\begin{equation}\label{eq:pr}
 \dR(FH)=\dR F+\Ad_F\dR H,\qquad
 \dR(F^{-1})=-\Ad_{F^{-1}}\dR F .
\end{equation}
They follow by differentiating multiplication in each entry. The right Maurer--Cartan identity is
\begin{equation}\label{eq:mc}
   d(\dR F)(v,w)=[\dR F(v),\dR F(w)] .
\end{equation}
On $G$ this follows by evaluating on right-invariant fields, whose bracket has the opposite sign from the Lie algebra bracket. Pullback gives the general identity. See \cite{hall,rossmann} for the Lie calculus used below.

Put $\beta=\la\circ\dR\mathrm{id}_G$. Thus $\beta$ is nowhere zero, and $d\beta$ on $\ker\beta$ has constant rank $2k$. We recall the relevant normal form of the Pfaff--Darboux theorem \cite{bryant,eds}. We include the reduction because the distinction between a form and its kernel is important here.

\begin{lemma}\label{lem:pfaff}
Near the identity there are centred coordinates $(u,v,z,w)$ with $u,v\in\R^k$, $z\in\R$ and $w\in\R^{d-1-2k}$ such that
\begin{equation}\label{eq:pfaff}
                \beta=f\left(dz+\sum_{j=1}^k u_j\,dv_j\right)
\end{equation}
for a nowhere zero smooth function $f$.
\end{lemma}
\begin{proof}
Let $\mathcal H=\ker\beta$. Its characteristic distribution
$\mathcal D=\rad(d\beta|_{\mathcal H})$ is smooth by the constant rank assumption. A vector field $Y$ in $\mathcal H$ is in $\mathcal D$ precisely if $\mathcal L_Y\beta$ is a multiple of $\beta$, by Cartan's formula. For two such fields $Y,Z$, one has $\beta([Y,Z])=-d\beta(Y,Z)=0$, and the commutator of their Lie derivatives preserves the line spanned by $\beta$. Hence $\mathcal D$ is involutive.

Take Frobenius coordinates along its leaves \cite{lee}. The flows along the leaves preserve $\mathcal H$, so it is the inverse image of a hyperplane field on the local transverse slice of dimension $2k+1$. To see this explicitly, in the product chart the coordinate fields in the leaf directions kill $\beta$ by contraction and differentiate it into multiples of itself. Dividing by a nonzero transverse coefficient gives a one-form with coefficients independent of the leaf variables. Its transverse restriction $\gamma$ is a contact form since $d\gamma$ on its kernel has rank $2k$.

For completeness choose linear coordinates on the slice in which $\gamma(0)=dz$ and $d\gamma(0)$ on $\ker dz$ equals $\sum du_j\wedge dv_j$. Put $\gamma_0=dz+u\cdot dv$ and $\gamma_t=(1-t)\gamma_0+t\gamma$. At the centre all the $\gamma_t$ are contact and by compactness of $[0,1]$ they remain so on a common neighbourhood. Solve uniquely for $Y_t\in\ker\gamma_t$ by
\[
          (\iota_{Y_t}d\gamma_t)|_{\ker\gamma_t}
                      =-\dot\gamma_t|_{\ker\gamma_t}.
\]
The field is smooth and vanishes at the centre. Its flow $\phi_t$ exists up to time one after shrinking the chart. By the pullback differentiation formula the derivative of $\phi_t^*\gamma_t$ is a smooth multiple of itself, since $\dot\gamma_t+\mathcal L_{Y_t}\gamma_t$ kills $\ker\gamma_t$. Integrating gives the required form on the slice and then on the product. This is the contact version of the deformation argument in \cite{moser,geiges}. The same proof works for $k=0$ with zero-dimensional contact planes.
\end{proof}

\subsection{A second-order cancellation}

Call $F$ horizontal if $F^*\beta=0$. For such $F$, the individual right quotient is especially small in its $\la$ component.

\begin{lemma}\label{lem:cubic}
In a relatively compact coordinate ball for a horizontal $F$, after shrinking if needed, one has
\begin{align}
  A(y,\xi)&=\log(F(y+\xi)F(y)^{-1})
          =\dR F_y(\xi)+O(\|\xi\|^2),\label{eq:lin}\\
  \la(A(y,\xi))&=O(\|\xi\|^3).\label{eq:cubic}
\end{align}
The constants can be chosen uniformly in the centre $y$.
\end{lemma}
\begin{proof}
Set $L(t)=A(y,t\xi)$. The curve $\exp L(t)$ has right velocity $\dR F_{y+t\xi}(\xi)$, killed by $\la$. The differential of the exponential in right coordinates gives
\[
           \dR(\exp L)(\partial_t)
        = L'(t)+\tfrac12[L(t),L'(t)]+O(\|L(t)\|^2\|L'(t)\|).
\]
This is the Taylor expansion of $\int_0^1\exp(s\ad L)L'\,ds$ \cite{hall}. At $t=0$ the velocity and its derivative are $L'(0)$ and $L''(0)$ since $L(0)=0$ and $[L'(0),L'(0)]=0$. Both are killed by $\la$. Apply Taylor's theorem in $\xi$ at zero, bounding the third derivatives uniformly on a smaller closed ball.
\end{proof}

The uniformity in $y$ is crucial. A collision involves two nearby points of each patch. Their distance can be arbitrarily small compared with either distance to the origin.

\subsection{The three discs}

Split $\R^{d-1-2k}=W_1\oplus W_2\oplus W_3$ with $\dim W_i=a_i$. In the coordinates of Lemma~\ref{lem:pfaff} use
\begin{equation}\label{eq:discs}
 \begin{split}
          F_1(b,w_1)&=(b,0,0,w_1),\\
          F_2(b,w_2)&=(0,b,0,w_2),\\
          F_3(b,w_3)&=(b,b,-\|b\|^2/2,w_3).
 \end{split}
\end{equation}
The variables are independent in the three rows. In the third row $d(-\|b\|^2/2)=-b\cdot db$. Thus all three are horizontal.

\begin{proof}[Proof of Theorem~\ref{th:local}]
Suppose no choice of neighbourhoods and positive constant works. Choose pairs of parameter tuples tending to zero such that, writing $\xi_i=x_i-y_i$ and $\rho^2=\sum_i\|\xi_i\|^2>0$, the left side of \eqref{eq:quant} is $o(\rho^2)$. Take a subsequence with the tuple $(\xi_i/\rho)_i$ converging to a unit vector. For $A_i=A(y_i,\xi_i)$ formed using $F_i$, \eqref{eq:lin} yields
\[
                       A_i/\rho\longrightarrow v_i
\]
where $v_i$ are the derivatives at zero applied to the limiting parameter vectors. At least one is nonzero by injectivity of the differentials. The Baker--Campbell--Hausdorff formula to order two \cite{hall,rossmann} gives
\begin{equation}\label{eq:bch}
  o(\rho^2)=\sum_i A_i+\tfrac12\sum_{i<j}[A_i,A_j]+O(\rho^3)
\end{equation}
as an equality of vectors, with the left side denoting the logarithm. At order one we have $\sum_i v_i=0$. Since the $W_i$ are complementary, the $w$ components vanish separately. The remaining components in the $(u,v)$ plane must be
\[
                        (-b,0),\quad (0,-b),\quad (b,b)
\]
with $b\ne0$. In case $k=0$ this is already impossible.

Apply $\la$ to \eqref{eq:bch} and divide by $\rho^2$. The individual linear terms tend to zero by \eqref{eq:cubic}. The sum of the three bracket pairings reduces to $B_\la(v_1,v_2)$ by $v_3=-v_1-v_2$. At the centre of \eqref{eq:pfaff} the term $df\wedge(dz+u\cdot dv)$ vanishes on the horizontal planes. Hence
\[
              0=\tfrac12 B_\la(v_1,v_2)=\tfrac12 f(0)\|b\|^2,
\]
which is impossible.
\end{proof}

\begin{proposition}\label{prop:linear}
Every triple of nonnegative integers of sum at most $d$ occurs in any identity neighbourhood. For these dimensions the bound \eqref{eq:quant} can be replaced by a positive constant times $\rho$.
\end{proposition}
\begin{proof}
Choose independent subspaces of $\g$ of the indicated dimensions, meaning their sum is direct, and exponentiate small balls. The derivative of the logarithm of the ordered product in the three increments at the origin is addition on this direct sum. If there were no uniform linear lower bound on any small neighbourhood, the normalization by $\rho$ just used would give a nonzero vector in its kernel.
\end{proof}

The exponent two in \eqref{eq:quant} is optimal when $S>d$. At any fixed matched tuple, the derivative in the increments has a nonzero kernel by dimensions. Vary the increments along a nonzero ray in that kernel and keep the reference endpoints fixed. The logarithm is $O(\rho^2)$ by smoothness. This rules out a uniform lower bound with any exponent less than two.

\section{Cyclic families and the first reduction}\label{s:cyclic}

The upper bound requires a family of maps for which the TPP condition links different parameter values. We separate out the geometric problem so that no genericity assumption on $\g$ or on the submanifolds is needed.

\subsection{Why one more parameter is shared}

Suppose we find three collections of points of the original patches parametrized by a common variable $z$ and private variables $r_i$. After independent constant right translations they take the form
\[
                       A(z)F_i'(z,r_i)
\]
with $F_i'$ in a proper subgroup. If the three quotients are all taken at one fixed $z$, the common conjugation drops out. Counting only these fixed-$z$ triples would discard the dimension of the parameter $z$. To retain it, the first quotient may run from one parameter to the next, the second from the next to the third, and the third back to the first. This cancels all intermediate translations.

\begin{definition}\label{def:cyclic}
Let $B$ be an open ball in a vector space $V$ of dimension $h$. For $i=1,2,3$ let $X_i$ be open balls of dimensions $n_i$, and let $f_i:B\times X_i\to G$ be smooth. A zero-dimensional ball consists of a point. The maps form a \emph{cyclic family} if the following implication holds with $b_4=b_1$:
\begin{equation}\label{eq:cycle}
 \begin{split}
  &\prod_{i=1}^3 f_i(b_i,x_i) f_i(b_{i+1},y_i)^{-1}=1\\
  &\qquad\Longrightarrow\qquad
     b_1=b_2=b_3,\qquad x_i=y_i\quad(1\le i\le3).
 \end{split}
\end{equation}
Write $n=n_1+n_2+n_3$ and $M=n+h-d$.
\end{definition}

For $h=0$ these are parametrizations with the ordinary TPP and with injectivity in each slot. One can test \eqref{eq:cycle} in an arbitrarily small product of balls. If a family is cyclic then any such restriction, using the same base ball in all three factors, remains cyclic. Moreover replacing $f_i$ by $A(b)^{-1}f_i(b,x_i)c_i$ with fixed $c_i\in G$ and common smooth $A$ preserves the condition. The product is conjugated by $A(b_1)^{-1}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\node[draw,circle,ink] (1) at (0,3) {$b_1$};
\node[draw,circle,ink] (2) at (4,0) {$b_2$};
\node[draw,circle,ink] (3) at (-4,0) {$b_3$};
\draw[->,sea] (1) -- node[above,sloped] {$f_1(b_1,x_1)f_1(b_2,y_1)^{-1}$} (2);
\draw[->,sea] (2) -- node[below] {$f_2(b_2,x_2)f_2(b_3,y_2)^{-1}$} (3);
\draw[->,sea] (3) -- node[above,sloped] {$f_3(b_3,x_3)f_3(b_1,y_3)^{-1}$} (1);
\end{tikzpicture}
\caption{The base variables occur at the vertices of a directed triangle. Each edge contributes one right quotient. A common change at a vertex cancels in the ordered product up to conjugation.}
\end{figure}

\begin{theorem}[Dimension bound for cyclic families]\label{th:dim}
Include the case $d=0$ with $P=0$. There is no cyclic family satisfying both
\begin{equation}\label{eq:forbid}
                      M\ge P,\qquad M+h>0 .
\end{equation}
\end{theorem}

For an ordinary triple this gives $S\le d+(P-1)_+$. In a positive-dimensional base the exclusion also covers $M=P=0$. This case will be needed when a new base appears at the equality threshold of the ordinary problem.

Our main step is the following more precise implication. An empty tangent direction or a group of dimension zero is permitted in its conclusions.

\begin{proposition}[Reduction step]\label{prop:desc}
Let a cyclic family satisfy $d>0$, $M+h>0$ and $M\ge P-1$. There is a cyclic family in a Lie group $G'$ of dimension $d'<d$. With $M',P'$ defined as above for that family, one has, for some integers $c\ge1$, $0\le k\le P$ and $q\ge0$,
\begin{equation}\label{eq:step}
               P'\le P-k,\qquad M'\ge M+c-k+q .
\end{equation}
Here $c$ is a codimension of a sum of tangent spaces and $2k$ is a bracket rank. The auxiliary integer $q$ measures a restricted symplectic rank.
\end{proposition}

We prove Proposition~\ref{prop:desc} over the next several sections. Its formulation uses a one-unit allowance in $M\ge P-1$ to keep the limiting case in the same argument.

\subsection{Choosing regular neighbourhoods}

We describe precisely how points of constant rank are used. For a smooth field of linear maps between vector bundles, the locus where the rank is locally constant is open and dense. In every nonempty open set choose the largest rank occurring there. A nonvanishing minor yields the required smaller open set. The same statement applies to a differential. Kernels, images and their quotients are smooth vector bundles on constant-rank patches.

In what follows these choices are made successively. We first choose a product neighbourhood in the variables $(b,x_1,x_2,x_3)$. After the incidence space is formed we may have to choose a smaller open set in the incidence space. We keep an open neighbourhood in the full incidence space whenever differentiating a map in ambient directions. In particular the ranks need not be constant at every point of the original parameter domain. Since we can start inside any nonempty open set, conclusions about points reached in this way hold on a union of open patches dense in the initial domain when their hypotheses hold everywhere. We use this observation only for local statements.

\begin{lemma}[Pair differentials]\label{lem:pair}
On a nonempty product neighbourhood with common base $b$, the maps
\[
        (b,x_i,x_{i+1})\longmapsto
             f_i(b,x_i)^{-1}f_{i+1}(b,x_{i+1})
\]
are all immersive, where indices are taken cyclically. In particular the images
\begin{equation}\label{eq:Ui}
 U_i=\left\{(\dR f_i(s,v_i),s):s\in V,\ v_i\in\R^{n_i}\right\}
                 \subseteq\g\oplus V
\end{equation}
have dimensions $n_i+h$ and pairwise zero intersection.
\end{lemma}
\begin{proof}
Suppose two values of the pair map agree at $(b,x_i,x_{i+1})$ and $(a,y_i,y_{i+1})$. Rearranging gives
\[
 f_i(b,x_i)f_i(a,y_i)^{-1}
 f_{i+1}(a,y_{i+1})f_{i+1}(b,x_{i+1})^{-1}=1 .
\]
The unused quotient can be taken to be the identity with both bases $b$. Cyclic rotation of the product does not affect its equality to one. By \eqref{eq:cycle} the two triples of arguments coincide. As in Lemma~\ref{lem:pack}, injectivity gives a dense open immersion locus. Its inverse image under the open coordinate projection from the full common-base domain is dense and open. Intersect all three loci and shrink to a product.

By \eqref{eq:pr} the differential vanishes precisely on the vectors for which the two right velocities agree with the same base velocity. Taking the other fibre velocity zero in such a test proves injectivity of the map to each $U_i$. Taking arbitrary velocities proves that the pair intersects only at zero.
\end{proof}

\begin{lemma}[A common annihilator]\label{lem:codim}
Under $M+h>0$, on the preceding patch
\[
                  L=U_1+U_2+U_3\subset\g\oplus V
\]
has codimension $c\ge1$. After shrinking take $c$ constant and put $m=M+c$. Then $n_i\ge m$ for each $i$.
\end{lemma}
\begin{proof}
Differentiate the left side of \eqref{eq:cycle} at a matched tuple with common base. Its range in $\g$ is exactly
\[
                         \{u:(u,0)\in L\}.
\]
Indeed its base velocities enter through the three differences $s_i-s_{i+1}$, with sum zero. Conversely every triple of elements of $V$ summing to zero is of this form. The private velocity differences are arbitrary.

If $c=0$, the product map is a submersion at that tuple. Its identity fibre near the tuple has dimension $3h+2n-d$ by the implicit function theorem. The allowed diagonal has dimension $h+n$. The former exceeds the latter by $2h+n-d=M+h$. This contradicts \eqref{eq:cycle}. Finally, the direct sum of the other two planes lies in $L$, whence
\[
                    n-n_i+2h\le d+h-c .
\]
Rearrangement gives $n_i\ge M+c$.
\end{proof}

\section{Common annihilators and their variation}\label{s:inc}

\subsection{Two spaces of parameters}

Write $p=(b,x_1,x_2,x_3)$ and $U_i=U_i(p)$. Define
\[
 \mathcal I=\{(p,\la,\theta):(\la,\theta)\in\ann L(p),
                     \quad(\la,\theta)\ne0\}
\]
in the product of the preceding patch with $\g^*\oplus V^*$. It is a vector bundle of rank $c$ with its zero section removed. The map to $p$ is a submersion. Since every $U_i$ projects onto $V$, the condition $\la=0$ forces $\theta=0$. Thus $\la\ne0$ on $\mathcal I$.

The second projection is
\begin{equation}\label{eq:pi}
         \pi:\mathcal I\longrightarrow\g^*\oplus V^*\oplus V,
            \qquad (p,\la,\theta)\longmapsto(\la,\theta,b).
\end{equation}
By the constant rank theorem we can work near a point where $\pi$ maps submersively onto a local embedded image $C$. The order of the three coordinates in \eqref{eq:pi} will be retained in writing tangent vectors. Denote by $T$ the tangent space of $C$ at the projected point. Its projection onto the last component $V$ is onto, by the first bundle projection. When moving inside a single fibre of $\pi$ in this chart, $T$ is fixed.

\begin{lemma}[Independent vertical variations]\label{lem:vert}
In the space $T^{\rm vert}=\{(\dot\la,\dot\theta,0)\in T\}$ there is a distinguished $c$-dimensional space $\ann L$ from varying only the covector. Modulo it, the variations of one $x_i$ at a time have independent images of dimensions $t_i$ with
\begin{equation}\label{eq:t}
   t_i\le n_i-m,\qquad
   \dim T=h+c+t,\qquad t=t_1+t_2+t_3 .
\end{equation}
\end{lemma}
\begin{proof}
For fixed $p$ one can move along arbitrary directions of the punctured annihilator fibre. If only $x_i$ moves in the first projection, any lift gives covector derivatives annihilating both $U_j$ with $j\ne i$. The lift exists by the bundle description, and the difference between two such derivatives lies in $\ann L$. Restriction to $U_i$ therefore detects the class faithfully. In particular if the sum of three classes vanishes, restricting to $U_i$ shows that the $i$th class vanishes. This proves independence. The classes span because the tangent space of the product of the $X_i$ is the direct sum of its three factors.

The restrictions are functionals on $L/(U_j+U_l)$ for $\{i,j,l\}=\{1,2,3\}$. Its dimension is
\[
                 d+h-c-(n_j+n_l+2h)=n_i-m .
\]
This proves the bound and the dimension formula follows from surjectivity onto $V$.
\end{proof}

Set $e_i=n_i-m-t_i$, $e=e_1+e_2+e_3$. In particular
\begin{equation}\label{eq:d}
               n_i=m+t_i+e_i,\qquad
               d=2m+e+t+h+c .
\end{equation}
To verify the second identity use $n=3m+t+e$ in $m=n+h-d+c$. We keep $e_i$ separate from the rank $t_i$. There can be tangent directions detected by neither the variation of the covector nor the other two planes.

\subsection{An alternating space with two extra summands}

Use the space $E=\g\oplus V\oplus V^*$. Under the pairing
\begin{equation}\label{eq:pairing}
  \langle(\dot\la,\dot\theta,\dot b),(u,s,\zeta)\rangle
              =\dot\la(u)+\dot\theta(s)+\zeta(\dot b),
\end{equation}
$T$ is a subspace of $E^*$. Define the alternating form
\begin{equation}\label{eq:omega}
 \Omega((u,s,\zeta),(u',s',\zeta'))=
                B_\la(u,u')+\zeta(s')-\zeta'(s).
\end{equation}
It is evaluated at a single point, so no choice of symplectic connection on the bundle is needed. Write
\[
  2k=\rank B_\la,\quad R=R_\la,\quad J=\ann T\subset E,\quad
  R_0=J\cap R ,
\]
identifying $R$ with $R\oplus0\oplus0=\rad\Omega$. In particular
\begin{equation}\label{eq:rzero}
     R_0=\{u\in R: \dot\la(u)=0\text{ for all }(\dot\la,\dot\theta,\dot b)\in T\}.
\end{equation}
We use the full $T$ in this definition, including the directions in which the base varies. Let $v$ be the rank of $T\to R^*$ given by restriction of $\dot\la$, and set
\[
              h_0=\dim T-v,\qquad \ell=m-k .
\]
The hypotheses of Proposition~\ref{prop:desc} imply $\ell\ge0$ since $m=M+c\ge P$ and $k\le P$.

Define the three spaces
\begin{equation}\label{eq:Fi}
              F_i=\{(u,s,\zeta)\in J:(u,s)\in U_i\}.
\end{equation}
We again shrink to obtain constant ranks for the spaces in use. As elsewhere, $R$ and $R_0$ depend only on the point of $C$, while $F_i$ can depend on the lift.

\begin{lemma}\label{lem:dims}
One has
\begin{equation}\label{eq:dims}
       d'=\dim R_0=2\ell+e+h_0,\qquad
       \dim F_i=m+h+e_i .
\end{equation}
The projection $F_i\to U_i$ is injective.
\end{lemma}
\begin{proof}
By definition $\dim R_0=d-2k-v$. Substituting \eqref{eq:d} and $h_0=h+c+t-v$ gives the first identity. For the second, an element $(u,s)\in U_i$ automatically annihilates $\ann L$ and the variations in Lemma~\ref{lem:vert} from the other two slots. To annihilate the remaining vertical variations costs exactly $t_i$ dimensions by the faithful restriction in that lemma. Once this is achieved the functional
\[
             (\dot\la,\dot\theta,\dot b)\longmapsto
                    -\dot\la(u)-\dot\theta(s)
\]
on $T$ factors uniquely through $\dot b\in V$. Its representing covector is exactly the $\zeta$ required in \eqref{eq:Fi}. This proves injectivity and gives $\dim F_i=n_i+h-t_i=m+h+e_i$.
\end{proof}

\subsection{The sign in the isotropy identity}

Let $\alpha_i$ denote the right logarithmic differential of $f_i$ pulled back to $\mathcal I$. On this space
\[
                     \la(\alpha_i)+\theta(db)=0
\]
as a scalar one-form. For two tangent vectors write their images under $d\pi$ as $\eta=(\dot\la,\dot\theta,s)$ and $\widetilde\eta=(\widetilde\la,\widetilde\theta,\widetilde s)$ and their $i$th right velocities as $u_i,\widetilde u_i$. Differentiating the scalar one-form and using \eqref{eq:mc} gives
\begin{equation}\label{eq:variation}
 0=B_\la(u_i,\widetilde u_i)
 +\dot\la(\widetilde u_i)+\dot\theta(\widetilde s)
 -\widetilde\la(u_i)-\widetilde\theta(s).
\end{equation}

\begin{lemma}\label{lem:isotropic}
Each $F_i$ is isotropic for $\Omega$.
\end{lemma}
\begin{proof}
Choose any $(u_i,s,\zeta)$ and $(\widetilde u_i,\widetilde s,\widetilde\zeta)$ in $F_i$. Lift the corresponding parameter velocities to $\mathcal I$. This is possible because the first projection is a submersion and we are considering one slot at a time. Since each of the two chosen elements belongs to $J$, one has
\[
 \dot\la(\widetilde u_i)+\dot\theta(\widetilde s)=-\widetilde\zeta(s),
 \qquad
 \widetilde\la(u_i)+\widetilde\theta(s)=-\zeta(\widetilde s).
\]
Substitution in \eqref{eq:variation} gives precisely the vanishing of \eqref{eq:omega}.
\end{proof}

\subsection{The Lie algebra available for reduction}

\begin{lemma}\label{lem:smaller}
The space $R_0$ is a Lie subalgebra, $d'<d$, and its maximum bracket rank $2P'$ satisfies $P'\le P-k$.
\end{lemma}
\begin{proof}
We already know that $R$ is a subalgebra. Take $u,w\in R_0$ and a curve through the point in $C$ with any given velocity in $T$. Since $\dim R$ is constant on the chosen patch, extend $u,w$ smoothly along that curve to elements of the corresponding radicals $R_{\la(\tau)}$. Derive at $\tau=0$ the identity
\[
                    \la(\tau)([u(\tau),w(\tau)])=0 .
\]
The two terms involving derivatives of $u,w$ vanish since $w,u\in R$ at zero. Thus $\dot\la([u,w])=0$. This argument holds for each tangent direction of $C$, proving $[u,w]\in R_0$.

The curve that rescales $(\la,\theta)$ at fixed $p$ puts $(\la,\theta,0)$ in $T$. Hence $R_0\subseteq\ker\la$ with $\la\ne0$. This proves strict dimension drop. Lemma~\ref{lem:drop} applied to $R_0$ gives the rank inequality.
\end{proof}

The dimension drop can occur even when $B_\la=0$. Discarding the radial variation by projectivizing the annihilator bundle at the start would remove the immediate proof of strict drop in that case.

\section{Three momenta on a common level}\label{s:moment}

Our aim is to exhibit a new base and three new private parameter spaces. The tangent computation in this section determines their dimensions. Passing from it to actual maps requires two more facts. A joint level has product coordinates over its projected image, and the points in it can be compared inside a single smaller group. We prove those facts separately in Section~\ref{s:transport}.

\subsection{Passing to the symplectic quotient}

Write $\overline E=E/R$ for the symplectic quotient with form $\overline\Omega$. Use bars for images, and set
\[
      A_i=\overline{F_i},\qquad
      D=(\overline J)^{\perp_{\overline\Omega}},\qquad
      E_i=F_i\cap R .
\]
The notation $E_i$ will only be used for these subspaces of $R_0$. The dimension of $\overline E$ is $2(k+h)$. Isotropy of $A_i$ gives nonnegative integers $\delta_i$ with
\begin{align}
    \dim A_i&=k+h-\delta_i,\qquad \delta=\sum_i\delta_i,\label{eq:defect}\\
    b_i'=\dim E_i&=\ell+e_i+\delta_i .\label{eq:bi}
\end{align}
The last identity follows by subtraction from \eqref{eq:dims}. Also
\begin{equation}\label{eq:dimD}
  \dim D=2(k+h)-\dim J+\dim R_0
         =\dim T-v=h_0.
\end{equation}

For the tangent interpretation of $D$, define
\[
 T_0=\{(\dot\la,\dot\theta,s)\in T: \dot\la|_R=0\}.
\]
Given $\eta\in T_0$ there is exactly one class $\overline a\in\overline E$ satisfying
\begin{equation}\label{eq:correspond}
                         \eta+\Omega(a,-)=0 .
\end{equation}
Indeed the image of the contraction map of $\Omega$ equals the annihilator of $R$. Since $\eta$ vanishes on $J$, this class lies in $D$. Conversely every such class gives an element of $T_0$, by the double annihilator identity. In components a representative of the class has the form
\begin{equation}\label{eq:repr}
       a=(u,s,-\dot\theta),\qquad
       \dot\la=-B_\la(u,-).
\end{equation}
This explains the two signs chosen in \eqref{eq:omega}. In particular the $V$ and $V^*$ components are determined exactly, even when $u$ is only determined modulo $R$.

\subsection{Differentiating the three momenta}

Define maps on $\mathcal I$ by
\begin{equation}\label{eq:mom}
         \mu_i=\la\circ\Ad_{f_i(b,x_i)},\qquad
         \mu=(\mu_1,\mu_2,\mu_3).
\end{equation}
We call these the momenta only to distinguish a covector measured in the three moving frames from its value $\la$ in the fixed frame. No regular value assumption is made on these maps. For fixed $w\in\g$ and a curve of right velocity $u_i$, differentiation gives
\[
    \frac{d}{dt}\big(\la(\Ad_{f_i}w)\big)
       =\dot\la(\Ad_{f_i}w)+\la([u_i,\Ad_{f_i}w]).
\]
Thus
\begin{equation}\label{eq:fixed}
           d\mu_i=0\ \text{on a vector}\quad\Longleftrightarrow\quad
                          \dot\la+B_\la(u_i,-)=0
\end{equation}
on that vector. In particular, one fixed momentum already forces $d\pi$ of this vector to lie in $T_0$.

\begin{lemma}[Tangent space of a joint level]\label{lem:tangent}
Under \eqref{eq:correspond} one has
\[
            d\pi(\ker d\mu)\simeq D\cap A_1\cap A_2\cap A_3 .
\]
The kernel of this restriction of $d\pi$ identifies by the three right velocities with $E_1\oplus E_2\oplus E_3$ as an external direct sum.
\end{lemma}
\begin{proof}
First consider a vector killing $\mu_i$ for the single index $i$. In \eqref{eq:variation} the bracket and the term involving $\dot\la$ cancel by \eqref{eq:fixed}. Thus
\begin{equation}\label{eq:Jmember}
     \widetilde\la(u_i)+\widetilde\theta(s)-\dot\theta(\widetilde s)=0
              \qquad\text{for every }\widetilde\eta\in T .
\end{equation}
All $\widetilde\eta$ occur because $\pi$ is submersive onto $C$. This puts $(u_i,s,-\dot\theta)$ in $J$ and hence in $F_i$. It represents the class of \eqref{eq:repr}. Applying this for all three $i$ gives the required inclusion.

Conversely, choose a class in the intersection, and let $\eta\in T_0$ be its corresponding tangent vector. Choose representatives $a_i$ in the three $F_i$. Their differences belong to $R$, so they have the same last two components $s,-\dot\theta$. They prescribe a single base velocity and three compatible private velocities by \eqref{eq:Ui}. In particular each right velocity $u_i$ satisfies \eqref{eq:fixed} for the desired $\dot\la$.

Lift the resulting tangent vector of the parameter product to $\mathcal I$ using the first projection. Its actual covector derivatives $\widehat\la,\widehat\theta$ might differ from the desired ones. For this lift the identity \eqref{eq:variation} holds against every second tangent vector. For the desired derivatives the same identity holds algebraically by \eqref{eq:fixed} and \eqref{eq:Jmember}. Subtracting the two identities gives
\[
      (\dot\la-\widehat\la)(\widetilde u_i)
       +(\dot\theta-\widehat\theta)(\widetilde s)=0 .
\]
The pairs $(\widetilde u_i,\widetilde s)$ exhaust $U_i$ for each $i$. The difference is therefore in $\ann L$ and can be added to the provisional lift by a pure covector variation. The corrected vector is tangent to $\mathcal I$ and kills all three momenta.

When $\eta=0$, the representatives may be chosen independently in $F_i\cap R$. The same lifting argument gives every such triple of right velocities. They determine the tangent uniquely since $s=0$, the covector derivatives vanish and the private derivatives are injective. The direct sum here is a statement about separate slots. Independence of the three subspaces inside $R_0$ is a stronger assertion which we have not used.
\end{proof}

\subsection{How much common variation is left?}

Put
\[
           h'=\dim(D\cap A_1\cap A_2\cap A_3),\qquad
           2q=\rank(\overline\Omega|_D).
\]
A direct count of codimensions in $\overline E$ would be too weak. The point is that $D$ is orthogonal to each $A_i$ since $F_i\subseteq J$.

\begin{lemma}[Common variation]\label{lem:common}
For any nonempty $I\subseteq\{1,2,3\}$,
\begin{equation}\label{eq:common}
 \dim\left(D\cap\bigcap_{i\in I} A_i\right)
      \ge h_0-2q-\sum_{i\in I}(\delta_i-q).
\end{equation}
In particular $h'\ge h_0-\delta+q$.
\end{lemma}
\begin{proof}
Let $D_0$ be the radical of the form on $D$. Its dimension is $h_0-2q$. For each $i$ consider the projection
\[
         D\subseteq A_i^{\perp_{\overline\Omega}}
                 \longrightarrow A_i^{\perp_{\overline\Omega}}/A_i .
\]
The target is symplectic of dimension $2\delta_i$ by \eqref{eq:defect}. A complement of $D_0$ in $D$ is nondegenerate and maps isomorphically onto a symplectic subspace of dimension $2q$, since the projection preserves its pairings. Thus $q\le\delta_i$. The image of $D_0$ is isotropic in the symplectic orthogonal of that subspace. Its dimension is at most $\delta_i-q$. On $D_0$ the kernel of the projection is exactly $D_0\cap A_i$. Counting the codimensions of all these kernels inside $D_0$ proves \eqref{eq:common}.
\end{proof}

The extra $q$ in the three-slot estimate is needed at equality. With two slots the expression simplifies to $h_0-\delta_i-\delta_j$. Neither estimate assumes that the $A_i$ are pairwise transverse in $\overline E$. Pairwise disjointness before taking a quotient would not imply that.

\begin{remark}[The dimension calculation]
If the new private dimensions are $b_i'$ and the new base has dimension $h'$, the resulting excess in the group of dimension $d'$ will be
\begin{equation}\label{eq:newM}
 \begin{aligned}
   M'&=\sum_i b_i'+h'-d'\\
     &=3\ell+e+\delta+h'-(2\ell+e+h_0)\\
     &=\ell+\delta+h'-h_0\ \ge\ \ell+q.
 \end{aligned}
\end{equation}
So far we have only shown that the dimensions are available in tangent spaces. The next section gives actual maps obeying the full nonlinear implication \eqref{eq:cycle}.
\end{remark}

\section{Transport into a smaller group}\label{s:transport}

We now construct the reduced family. There are two kinds of motion. Moving along a level of all three momenta is used for the construction. Moving a neighbourhood of that level, including transverse directions, is used to identify the smaller Lie algebra at different points.

\subsection{Product coordinates on the level}

Shrink $\mathcal I$ to a nonempty open set on which the ranks of $d\mu$ and of $(d\pi,d\mu)$ are constant, in addition to the preceding conditions. Let $p_*$ now denote a point of the incidence space, with all its coordinates included. Let $N$ be a local level of $\mu$ through $p_*$. By constant rank it is a manifold with tangent $\ker d\mu$. The restriction $\pi|_N$ has constant rank since the dimension of $\ker d\pi\cap\ker d\mu$ is constant. Its local image has dimension $h'$ by Lemma~\ref{lem:tangent}. Use coordinates $z$ on this image centred at $\pi(p_*)$, and denote the corresponding point of $C$ by $\gamma(z)$.

\begin{lemma}\label{lem:product}
After restriction, $N$ has product coordinates $(z,r_1,r_2,r_3)$ near zero with $r_i\in\R^{b_i'}$ such that
\begin{equation}\label{eq:product}
       (\la,\theta,b)=\gamma(z),\qquad
                         x_i=X_i(z,r_i).
\end{equation}
Each $r_i$ can be chosen as a list of affine coordinates on the original $x_i$ space.
\end{lemma}
\begin{proof}
At $p_*$ the kernel of the differential of $\pi|_N$ is the external direct sum in Lemma~\ref{lem:tangent}. The $i$th summand has only an $x_i$ component in the ambient coordinates on $\mathcal I$, and that component determines it injectively. Choose $b_i'$ linear functionals on $x_i$ giving coordinates on this summand, and subtract their values at $p_*$. Together with $z$ the resulting functions have invertible differential on $N$. Use the inverse function theorem and shrink to a product of open balls.

At nearby points the same functionals remain nonsingular on each of the corresponding summands, since the summands are smooth with fixed dimensions. A vector tangent to the $r_j$ coordinate only is vertical for $\pi|_N$. In the direct sum its $i$th component for $i\ne j$ is zero because all the chosen $r_i$ functionals vanish on this vector. Hence $\partial_{r_j}x_i=0$ whenever $j\ne i$. Integrating on a product chart gives exactly \eqref{eq:product}.
\end{proof}

We use this argument instead of assuming smoothness of the individual solution sets of the equations in each $x_i$. The constant rank assumptions were made on the joint level and its projection. The product structure is a consequence of the tangent description, even if separate defining equations have redundant rows.

Write
\[
 \begin{gathered}g_i(z,r_i)=f_i(b(z),X_i(z,r_i)),\\
 Q_i(z,r_i)=g_i(z,r_i)g_i(0,0)^{-1},\qquad
 A(z)=Q_1(z,0).\end{gathered}
\]
The symbols $Q_i$ here denote particular group elements. The common factor $A$ is a reference section. We will show
\begin{equation}\label{eq:recenter}
                f_i'(z,r_i)=A(z)^{-1} Q_i(z,r_i)\in G',
\end{equation}
where $G'$ is the connected immersed subgroup of $G$ with Lie algebra $R_0(p_*)$. Existence of this subgroup follows from the Lie subalgebra theorem \cite{knapp,lee}. Its dimension is $d'$ by Lemma~\ref{lem:smaller}. The argument will only use an identity chart of $G'$.

\subsection{Why the entire tangent space is transported}

The covectors $\mu_i$ fix a relation between adjoint actions at any two points of their level. To transport $R_0$, differentiation of this relation \emph{along the level alone} is insufficient, since \eqref{eq:rzero} imposes conditions from every direction of $T$.

\begin{lemma}[Transport]\label{lem:transport}
Let $\nu$ consist of one or more of the maps $\mu_i$ and assume $\nu$ has constant rank in an open neighbourhood in $\mathcal I$. Take $p_0,p_1$ sufficiently close on the same local level of $\nu$, and select a retained index $i$. Write $f_i(p)$ for its value at the parameters of $p$, and put
\[
                       a=f_i(p_1)f_i(p_0)^{-1}.
\]
Then
\[
      \Ad_a R(p_0)=R(p_1),\qquad
      \Ad_a R_0(p_0)=R_0(p_1).
\]
\end{lemma}
\begin{proof}
In constant rank coordinates $\nu$ is, up to a chart on its image, projection onto the first coordinates. Translation by the difference of the remaining coordinates gives a local diffeomorphism $\Phi$ of open subsets of $\mathcal I$ carrying $p_0$ to $p_1$ and preserving $\nu$. We may take a different $\Phi$ for each $p_1$. No uniform choice in the level parameter is required.

Put $a(p)=f_i(\Phi(p))f_i(p)^{-1}$. The definition \eqref{eq:mom} gives an identity of functions on an open set:
\begin{equation}\label{eq:transport}
                \la(\Phi(p))\circ\Ad_{a(p)}=\la(p).
\end{equation}
Since $\Ad$ preserves brackets, evaluation at $p_0$ carries $R(p_0)$ onto $R(p_1)$.

Fix $u\in R_0(p_0)$ and differentiate \eqref{eq:transport} on this fixed vector in an arbitrary tangent direction $v$ at $p_0$. With $\xi=\dR a_{p_0}(v)$, the result is
\begin{align*}
 d\la_{p_1}(d\Phi_{p_0}v)(\Ad_a u)
       +\la(p_1)([\xi,\Ad_a u])
                   &=d\la_{p_0}(v)(u).
\end{align*}
The right side vanishes by \eqref{eq:rzero}. The bracket term vanishes since $\Ad_a u\in R(p_1)$. As $v$ ranges over all tangent vectors, $d\Phi_{p_0}v$ ranges over the full tangent space at $p_1$. Its images under $d\pi$ exhaust the current $T$. Thus $\Ad_a u$ lies in the current $R_0$. The dimensions are equal, or one can apply the argument to $\Phi^{-1}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\foreach \x in {0,6.6}{
\fill[ink!4] (\x-2,-1.32) rectangle (\x+2,1.32);
\draw[ink!30] (\x-2,-1.32) rectangle (\x+2,1.32);
\foreach \y in {-0.85,0.85} {\draw[ink!45] (\x-1.8,\y)--(\x+1.8,\y);}
\draw[sea] (\x-1.8,0)--(\x+1.8,0);
\fill[ink] (\x,0) circle (2pt);
\draw[->,clay] (\x,0)--(\x+.55,1.15);
}
\draw[->,ink] (2,.6)--node[above] {$\Phi$} (4.6,.6);
\draw[->,sea] (2,0)--node[below] {same $\nu$} (4.6,0);
\node[below] at (0,0) {$p_0$};
\node[below] at (6.6,0) {$p_1$};
\node at (0,-1.8) {$R_0(p_0)$};
\node at (6.6,-1.8) {$R_0(p_1)$};
\draw[->,ink] (1,-1.8)--node[above] {$\Ad_a$} (5.6,-1.8);
\end{tikzpicture}
\caption{Constant rank coordinates. Translation along the green level extends to the surrounding levels. The sloping arrows indicate a variation transverse to the level and its image. Both enter the derivative of \eqref{eq:transport}.}
\end{figure}

\subsection{Integrating the velocity difference}

We isolate the group argument, since the same issue occurs again in the two-momentum step.

\begin{lemma}[Comparison of lifts]\label{lem:compare}
Suppose that two smooth paths in $\mathcal I$ over the same projected path in $C$ have a common starting point $p_*$. On the first path keep $\mu_i$ constant, and on the second keep $\mu_j$ constant, where $i=j$ is allowed. Assume the first path lies in a local level to which Lemma~\ref{lem:transport} applies with retained index $i$. Normalize the group paths on the right by their respective initial values, obtaining $a(\tau)$ and $b(\tau)$. Then
\[
                            a(\tau)^{-1} b(\tau)
\]
lies in the identity leaf of $R_0(p_*)$ for small $\tau$.
\end{lemma}
\begin{proof}
Let $u$ and $w$ be the two right velocities. Right multiplication by a constant has no effect on them. At time $\tau$ the projected tangent $\eta$ is the same on the two paths. Equation \eqref{eq:fixed} gives $w-u\in R$. By \eqref{eq:Jmember} the vectors $(u,s,-\dot\theta)$ and $(w,s,-\dot\theta)$ are both in $J$. Although computed at possibly different points of $\mathcal I$, the spaces $J,R$ are identical there because they depend on the projected point in the chosen image chart. Hence $w-u\in R_0$ at that point.

By \eqref{eq:pr} the right velocity of $a^{-1}b$ is $\Ad_{a^{-1}}(w-u)$. By Lemma~\ref{lem:transport} this belongs to the fixed $R_0(p_*)$. The right translates of this subalgebra form an involutive distribution. In a Frobenius chart near the identity the transverse coordinates have zero derivative along $a^{-1}b$, which starts at the identity. This proves the claim.
\end{proof}

Apply the lemma with first path on the reference section $r_1=r_2=r_3=0$ and second path in $N$ with coordinates $(z,r_i)$ in the indicated slot and remaining private coordinates zero. Use straight line segments from zero in the parameter chart, with the same $z$ on both paths. After shrinking the balls, every point on every segment gives a comparison inside one fixed Frobenius chart, by continuity on a smaller closed product. This proves \eqref{eq:recenter}. The maps into $G'$ are smooth because the local leaf is an embedded plaque and has the intrinsic subgroup chart there. Even if $G'$ is dense in a larger subgroup, we only use this plaque. The construction never infers smoothness of an arbitrary map to an immersed subgroup from set-theoretic membership.

\subsection{Preserving all matched parameters}

Take a cyclic product of the new maps with base variables $z_i$ and private variables $r_i,\widetilde r_i$. Suppose it is the identity of $G'$. It is then the identity of $G$. By \eqref{eq:recenter} and cancellation of adjacent factors, one has
\[
       \prod_{i=1}^3
            g_i(z_i,r_i) g_i(z_{i+1},\widetilde r_i)^{-1}=1,\qquad z_4=z_1.
\]
The original cyclic condition now gives
\begin{align}
 b(z_1)&=b(z_2)=b(z_3),\label{eq:matchb}\\
 X_i(z_i,r_i)&=X_i(z_{i+1},\widetilde r_i)
                         \quad(1\le i\le3).\label{eq:matchx}
\end{align}
It would be unjustified to infer equality of the $z_i$ simply from \eqref{eq:matchb}, as the projection onto the old base need not be injective.

For the pair in slot $i$ the original group values agree by \eqref{eq:matchb}--\eqref{eq:matchx}. The momentum $\mu_i$ is fixed throughout $N$. Since the adjoint action is invertible this gives $\la(z_i)=\la(z_{i+1})$. The plane $U_i$ at the two endpoints is also the same since it depends on just the common old base and the matched private coordinate. Both covectors $(\la,\theta)$ kill that plane and it projects onto $V$. Subtraction shows $\theta(z_i)=\theta(z_{i+1})$. Now all three components of $\gamma$ coincide. Its coordinates are $z$, so $z_i=z_{i+1}$. Finally the affine coordinate functions chosen in Lemma~\ref{lem:product} recover $r_i=\widetilde r_i$ from \eqref{eq:matchx}. This is exactly the new cyclic condition.

\begin{proof}[Conclusion of Proposition~\ref{prop:desc}]
The new family in $G'$ has the dimensions used in \eqref{eq:newM}, whence $M'\ge\ell+q=M+c-k+q$. Lemma~\ref{lem:smaller} supplies the dimension and rank bounds for its group.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dim}]
Induct on $d$. When $d=0$ the functions are locally constant. Varying one private endpoint or one base independently in \eqref{eq:cycle} shows $n=h=0$ locally. Thus $M+h=0$.

For $d>0$ suppose \eqref{eq:forbid} holds. Proposition~\ref{prop:desc} gives
\[
                  M'\ge P+1-k\ge P'+1 .
\]
Hence $M'\ge P'$ and $M'+h'>0$, contradicting the induction hypothesis in dimension $d'<d$. The induction statement included arbitrary $h'$, so no control of its size relative to the old $h$ is needed.
\end{proof}

\section{The limiting equality case}\label{s:end}

For an ordinary triple with $S>d$, Theorem~\ref{th:dim} gives $S\le d+P-1$. It remains to decide whether equality can hold when $K=P-1$. We prove a stronger statement about the common annihilator at equality.

\begin{theorem}[Regular supports at equality]\label{th:support}
Suppose an ordinary TPP triple has
\[
                    S=d+P-1>d .
\]
On a dense open subset of the product of its patches, the sum of the three right-translated tangent spaces is a hyperplane. Every nonzero $\la$ annihilating that hyperplane is regular and satisfies
\begin{equation}\label{eq:nonrad}
                              \la(R_\la)\ne0 .
\end{equation}
On the same open set, the tangent space of the local image of the annihilator bundle in $\g^*$ restricts injectively to $R_\la^*$.
\end{theorem}

\subsection{What the first descent forces}

Here $h=0$ and $M=P-1>0$. Apply the reduction on a nonempty open patch of the incidence manifold. We may start inside any of the regular neighbourhoods of Section~\ref{s:cyclic}. Make the further constant rank choices for all three pairs of momenta as well. Retain the notation of the reduction.

By \eqref{eq:newM} and Lemma~\ref{lem:smaller},
\[
         M'\ge\ell+q,\qquad
         \ell=M+c-k=P-1+c-k\ge P-k\ge P'\ge0 .
\]
Since $M'\ge P'$, Theorem~\ref{th:dim} requires $M'+h'\le0$. It follows that
\begin{equation}\label{eq:forced}
      M'=h'=\ell=q=P'=0,\qquad c=1,\quad k=P .
\end{equation}
In particular $R$ and $R_0$ are abelian. From \eqref{eq:newM} we obtain $\delta=h_0$. The three private dimensions $b_i'$ sum to $d'$.

It remains to show $h_0=0$. This is exactly injectivity of $T\to R^*$ since $h=0$. If $\la(R)=0$, then $T$ contains the nonzero element $\dot\la=\la$ from scaling, and this element vanishes on $R$. Consequently $h_0>0$ in that case. Proving $h_0=0$ will establish both conclusions.

\subsection{Fixing two momenta}

Suppose that $h_0>0$. Since $\delta=h_0$, we can arrange $\delta_3>0$ by cyclic permutation. By Lemma~\ref{lem:common},
\begin{equation}\label{eq:two}
    \dim(D\cap A_1\cap A_2)\ \ge\ h_0-\delta_1-\delta_2
                     =\delta_3>0 .
\end{equation}
Here $E=\g$, $\Omega=B_\la$, and the $U_i$ are the original right-translated tangent planes in $\g$. We need to integrate a nonzero class in \eqref{eq:two} to a curve. The lift must preserve the annihilator condition on the third patch, even though its momentum will be allowed to change.

\begin{lemma}\label{lem:pairmom}
In the case $h=0$, the image under $d\pi$ of $\ker d(\mu_1,\mu_2)$ corresponds under \eqref{eq:correspond} to $D\cap A_1\cap A_2$.
\end{lemma}
\begin{proof}
Necessity follows from \eqref{eq:fixed} and \eqref{eq:Jmember} for these two slots. Conversely choose a class in the indicated intersection. Let $\dot\la\in T$ be its corresponding vector. Choose representatives $u_i\in F_i$ for $i=1,2$ and the private velocities producing them.

Since $\dot\la$ is tangent to $C$, take a lift to $\mathcal I$ under $d\pi$. Keep its third private velocity. Replace the first two by the velocities just chosen. To see that this candidate is tangent to $\mathcal I$, lift the new triple of private velocities by the parameter bundle projection. Write $\widehat\la$ for the resulting covector derivative. For the first two slots the difference $\widehat\la-\dot\la$ vanishes on $U_i$ by the calculation in Lemma~\ref{lem:tangent}. For the third slot compare \eqref{eq:variation} for this lift with \eqref{eq:variation} for the original lift of $\dot\la$. The third right velocity has not changed. As there is no shared base, the equations differ only by the term $(\widehat\la-\dot\la)(\widetilde u_3)$, which therefore vanishes for every $\widetilde u_3\in U_3$. We can correct the lift by a variation in $\ann L$. It then has the desired derivative and kills both indicated momenta.
\end{proof}

\subsection{Finding a point with independent vertical velocities}

At a point of $\mathcal I$ write $E_i=F_i\cap R$ as in \eqref{eq:bi}. We will use
\begin{equation}\label{eq:direct}
                       R_0=E_1\oplus E_2\oplus E_3
\end{equation}
as an internal sum. The dimension identity $\sum b_i'=d'$ does not by itself prove this.

By \eqref{eq:forced} a local level of all three momenta has no projected variation. In the product chart of Lemma~\ref{lem:product}, $\la$ is fixed and the entire family consists of the three fibre patches. Put $H=G'$ and use the notation
\[
                   Y_i(r_i)=g_i(0,r_i)g_i(0,0)^{-1}.
\]
Section~\ref{s:transport} shows that they lie in $H$ and form an ordinary parametrized TPP triple. The Lie group $H$ is connected with abelian Lie algebra and hence abelian. The map
\[
        (r_1,r_2,r_3)\longmapsto Y_1(r_1)Y_2(r_2)Y_3(r_3)
\]
is injective. Indeed equality of two values can be reordered into the TPP relation in $H$. Its domain and target have the same dimension. Therefore its differential is invertible somewhere in the product chart, by the argument of Lemma~\ref{lem:pack}. The derivative in right coordinates is the sum of the three slot derivatives, since the adjoint action of $H$ on its Lie algebra is trivial. Their images are $E_i$ by Lemma~\ref{lem:tangent}. This proves \eqref{eq:direct} at the indicated point.

Choose that point for $p_*$. Recentring each patch on the right by its current value stays within the same subgroup. All the constant rank conditions have been imposed on open sets and the preceding choice was inside one of them. The pair intersection in \eqref{eq:two} therefore still has positive dimension. This argument also works when $d'=0$, with the empty parameter list.

\subsection{The collision from the pair level}

Select a nonzero class of $D\cap A_1\cap A_2$ at $p_*$. It gives a tangent vector in the pair level by Lemma~\ref{lem:pairmom}. As the pair map has constant rank in a neighbourhood in $\mathcal I$, there is a smooth curve $p(s)$ on its local level with this derivative. Define
\[
 \begin{gathered}A(s)=f_1(p(s)) f_1(p_*)^{-1},\qquad
 B(s)=f_2(p(s)) f_2(p_*)^{-1},\\
 C(s)=A(s)^{-1}B(s).\end{gathered}
\]
By Lemma~\ref{lem:compare}, applied to this single curve twice using the two retained indices, $C(s)$ lies smoothly in the initial subgroup $H$ for small $s$. In general neither $A(s)$ nor $B(s)$ need lie in $H$.

Let $u_i$ be the right velocity in slot $i$ at $s=0$. Then $C'(0)=u_2-u_1\in R_0$. We claim
\begin{equation}\label{eq:outside}
                          C'(0)\notin E_1+E_2 .
\end{equation}
Otherwise write $u_2-u_1=e_2-e_1$ for $e_i\in E_i$. Then $u_1-e_1=u_2-e_2\in U_1\cap U_2=0$. Both representatives lie in $R$, contradicting the nonzero choice of the class. This already gives a contradiction if $E_3=0$.

For the other case denote the three fibre elements recentered at $p_*$ by $y_i(r_i)$, with $y_i(0)=1$. Consider the map to $H$
\[
        (s,r_1,r_2,r_3)\longmapsto
                y_1(r_1) C(s) y_2(r_2)^{-1} y_3(r_3).
\]
The differential in the three private coordinates at zero is the direct sum map \eqref{eq:direct} with a minus sign in the second slot. It is invertible. The implicit function theorem provides smooth $r_i(s)$ starting at zero for which the displayed product is one. Differentiating this identity and using \eqref{eq:outside} shows that $y_3(r_3(s))$ has nonzero derivative at zero. It is different from the identity for sufficiently small nonzero $s$.

Shorten $y_i(r_i(s))$ to $y_i$. The equation now reads
\begin{equation}\label{eq:collision}
                    (y_1 A(s)^{-1})(B(s)y_2^{-1})y_3=1.
\end{equation}
Each factor in parentheses is a right quotient of two points of its original patch. Indeed $y_1$ and $A(s)$ have the same right normalization, so it cancels in their quotient. The same is true for $B(s)$ and $y_2$. The third factor is itself an original quotient. There is no shared base in the initial problem. Thus \eqref{eq:collision} is a legitimate collision and its third factor is nontrivial, which contradicts the TPP.

\begin{proof}[Completion of Theorem~\ref{th:support}]
The contradiction gives $h_0=0$ and hence \eqref{eq:nonrad} at all points on the selected rank patches. On each of these patches $c=1$. Scaling a nonzero covector leaves its bracket radical unchanged and scales the image of the covector map, preserving the restriction property. In particular the conclusions hold for every nonzero annihilator at the selected parameter points.

The construction begins in an arbitrary nonempty open product of the original patches. Each open incidence neighbourhood projects onto an open set in that product by the bundle projection. The union of the resulting open sets is therefore dense, proving the formulation of the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} and Corollary~\ref{th:format}]
If $S>d$, Theorem~\ref{th:dim} implies $S\le d+P-1$ and $P\ge2$. At equality Theorem~\ref{th:support} gives a regular covector with $\la(R_\la)\ne0$. By Lemma~\ref{lem:radial} this implies $K=P$. If $K=P-1$, integrality forces $S\le d+P-2=d+K-1$. Thus in every case the upper bound is \eqref{eq:main}.

For $K\ge2$ take a covector attaining $K$ and apply Theorem~\ref{th:local}. The three dimensions sum to $d+K-1$ and realize all the choices of \eqref{eq:format}. Conversely \eqref{eq:minslot} at this sum requires every dimension to be at least $K$. For $K\le1$ apply Proposition~\ref{prop:linear}. All the constructions allow shrinking around the identity.
\end{proof}

\subsection{What equality says about the three tangent planes}

The preceding proof gives extra geometric information for triples attaining the larger of the two possible rank bounds.

\begin{corollary}\label{cor:equality}
Under the hypotheses of Theorem~\ref{th:support}, at the regular points used in its proof the images of $F_i$ in $\g/R$ are Lagrangian. The space $J$ surjects onto $\g/R$ and
\[
             \dim T=1+\sum_i t_i\le\ind\g.
\]
In particular, if $\ind\g=1$, then on sufficiently small product neighbourhoods at these points all three submanifolds are horizontal for a common fixed invariant contact form.
\end{corollary}
\begin{proof}
Since $\delta=h_0=0$, all three defects vanish and $D=0$. This gives the Lagrangian and surjectivity assertions. The dimension bound follows from the injectivity of restriction to $R$ and \eqref{eq:t}. When the index is one, $\dim T=1$. Scaling gives the entire tangent space of the local covector image. Its projection into projective space has zero derivative, so the annihilator line is locally constant. Choose a single $\la$ on this line. By \eqref{eq:nonrad}, its restriction rank is $2P=d-1$. The three tangent spaces are annihilated by this one $\la$ in right coordinates, as required.
\end{proof}

This statement applies without a prior contact assumption. The contact condition is forced on the selected patches. No assertion about extension of the fixed form across the complement of the dense open set is needed.

\section{Reductive groups and triangular triples}\label{s:reductive}

We next evaluate the dimension theorem on real reductive Lie algebras. We use the Lie-algebraic definition of reductive, a direct sum of a semisimple algebra and an abelian center. Compactness of the group, a choice of faithful representation, and global linearity of $G$ will play no role in the evaluation.

\subsection{The rank calculation}

\begin{proposition}\label{prop:rankred}
For a reductive $\g$ with Cartan dimension $r$,
\[
                      P=K=(d-r)/2 .
\]
\end{proposition}
\begin{proof}
Take a nondegenerate invariant symmetric bilinear form $C$ equal to the Killing form on the semisimple summand and to a positive definite form on the center, with the summands orthogonal. Write $\la=C(H,-)$. Then
\[
                 B_\la(u,v)=C([H,u],v).
\]
In particular its radical is the centralizer of $H$.

Fix a real Cartan subalgebra $\h$. We use the usual complex root decomposition for the complexification of a real reductive algebra \cite{knapp,humphreys,jacobson}. The complexification of $\h$ is Cartan, each nonzero root space is orthogonal to it for $C$, and the zero root space is $\h_\C$. Orthogonality follows directly by applying invariance with an element of $\h_\C$ on which the root is nonzero. Thus $C|_{\h}$ is nondegenerate. Choose $H\in\h$ outside all root kernels and with $C(H,H)\ne0$. This is possible because each root is nonzero on the real form of the Cartan space and a nonzero real quadratic form has zero set with empty interior.

The centralizer is now $\h$, and $[\g,H]+\h=\g$ by the same root decomposition. This proves rank $d-r$ at $H$. To bound the rank globally, consider the smooth map
\[
           G\times\h\longrightarrow\g,\qquad
             (a,Y)\longmapsto\Ad_a Y .
\]
Its differential at $(1,H)$ is onto. Its image contains an open set in $\g$, and every element of the image has centralizer of dimension at least $r$ because $\h$ is abelian. Every minor of size $d-r+1$ of $\ad X$ is polynomial in $X$ and vanishes on this open set. It vanishes everywhere. This proves the desired upper bound, even when the chosen real Cartan subalgebra has conjugates that fail to meet other open regions of regular elements.

Finally $H$ itself is in the radical at $C(H,-)$ and $\la(H)=C(H,H)\ne0$. Lemma~\ref{lem:radial} proves $K=P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:red}]
In the nonabelian case $P\ge1$. With $d=2P+r$, Theorem~\ref{th:main} gives $\sm=3P+r-1$. Substitution yields
\[
            \frac{\sm}{3}-\frac{d-r}{2}=\frac{r-1}{3}.
\]
If $r=1$ no smaller sum can give a positive denominator. If $r>1$ the largest denominator gives the infimum. For abelian $\g$ use $r=d$, $K=0$.
\end{proof}

\subsection{Some explicit values}

The table uses real dimensions even for complex groups. For instance the Cartan subalgebra of diagonal trace-zero complex matrices in $\mathfrak{sl}(n,\C)$ has real dimension $2n-2$. For real groups of noncompact type the dimension of a maximal split torus may be smaller than the Cartan dimension in \eqref{eq:lieexp}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$G$ & $d$ & $r$ & $\sm$ & $\om$\\
\midrule
$\SL(2,\R)$ & 3 & 1 & 3 & $\infty$\\
$\SU(3)$ & 8 & 2 & 10 & 6\\
$\SL(3,\R)$ & 8 & 2 & 10 & 6\\
$\GL(3,\R)$ & 9 & 3 & 11 & $9/2$\\
$\SL(2,\C)$ & 6 & 2 & 7 & 6\\
$\SU(4)$ & 15 & 3 & 20 & $9/2$\\
$\mathrm{Sp}(4,\R)$ & 10 & 2 & 13 & 6\\
$\SO(7)$ & 21 & 3 & 29 & $9/2$\\
compact $G_2$ & 14 & 2 & 19 & 6\\
compact $E_8$ & 248 & 8 & 367 & $24/7$\\
\bottomrule
\end{tabular}
\caption{Dimension maxima and Lie exponents. Here $\mathrm{Sp}(4,\R)$ acts on a real space of dimension four. The dimension and rank conventions for the simple types are those of \cite{knapp,humphreys}.}
\label{tab:values}
\end{table}

For $\SU(n)$ and $\SL(n,\R)$ put $p=n(n-1)/2$. The optimal total is $3p+n-2$. The possible optimal triples for $n\ge3$ distribute $n-2$ extra dimensions among three slots of size $p$. One can distribute them evenly to within one. In particular the pseudo-exponent tends to two on this sequence of compact groups, even though the Lie exponent is always above three.

\subsection{One diagonal equation in the real special linear group}

The local normal form need not preserve any group structure on the three patches. We give an alternative attainment construction in $\SL(n,\R)$ by three global subgroups. This modifies the triangular construction for direct powers of \cite[Theorem 4.9]{bcgpu}. The leading minors used below are also familiar in the study of separating functions \cite[Lemma 2.13]{finite}.

Let $\Delta_j(B)$ be the determinant of the upper left $j$ by $j$ block of a real $N$ by $N$ matrix $B$. For $N\ge2$ define
\[
                    \chi(B)=\prod_{j=1}^{N-1}\Delta_j(B).
\]
On the group of lower triangular matrices with positive diagonal it is the positive character
\[
                         \chi(B)=\prod_{i=1}^N B_{ii}^{N-i}.
\]
The same argument below allows any strictly positive weights on the proper leading minors.

\begin{lemma}[Triangular test]\label{lem:tri}
Let $M$ be orthogonal, $U$ upper unitriangular and $B$ lower triangular with positive diagonal. Then
\[
                 MU=B,\quad \chi(B)=1
                    \quad\Longrightarrow\quad M=U=B=I .
\]
\end{lemma}
\begin{proof}
Multiplication by $U$ on the right performs determinant-one operations on the first $j$ columns among themselves. Hence $\Delta_j(B)=\Delta_j(M)$. Project the first $j$ columns of $M$ orthogonally onto the first $j$ coordinate directions. Their projected norms are at most one. Hadamard's inequality gives $|\Delta_j(M)|\le1$. As all the factors are positive and their product is one, equality holds for each $j<N$. The product of the projected norms is then one, so every one of the first $j$ columns already lies in the first $j$ coordinate directions. Thus $M$ preserves the full flag and is diagonal by orthogonality. Its diagonal equals the positive diagonal of $B$ and has entries in $\{\pm1\}$, giving $M=I$. Then $U=B$ proves the result.
\end{proof}

\begin{proposition}\label{prop:sl}
For $n\ge2$ the following subgroups in $\SL(n,\R)$ attain $\sm$:
\[
 \begin{gathered}\SO(n),\qquad
 \{U:U\text{ upper unitriangular}\},\\
 \{B:B\text{ lower triangular},\ B_{ii}>0,\ \chi(B)=1\}.\end{gathered}
\]
\end{proposition}
\begin{proof}
Each subgroup is its own right quotient set. Moving the third factor to the other side of \eqref{eq:tpp} and using Lemma~\ref{lem:tri} proves the TPP. The first two dimensions are $p=n(n-1)/2$. In the third group the log diagonal satisfies two independent linear equations with respective coefficient vectors
\[
                   (1,\ldots,1),\qquad(n-1,n-2,\ldots,0).
\]
The first is the determinant equation and the second comes from $\chi$. The $p$ strictly lower entries are unrestricted, giving total $3p+n-2$. For $n=2$ this is $3$ and the conclusion still holds.
\end{proof}

\subsection{Split semisimple Lie algebras}

The role of the character can be expressed intrinsically through an ordered adjoint representation. This gives a second construction for every split semisimple Lie algebra. Since we use local subgroups, no faithfulness condition on the global adjoint homomorphism is necessary.

\begin{proposition}\label{prop:split}
Let $\g$ be split semisimple of rank $r>0$, and $p=(d-r)/2$. There are TPP patches in local Lie subgroups of dimensions $p,p,p+r-1$.
\end{proposition}
\begin{proof}
Use a split Cartan subalgebra $\al$ and a Cartan involution $\vartheta$ acting on $\al$ by $-1$, as in the split real root decomposition \cite{knapp,helgason}. Choose $H_0\in\al$ outside all root hyperplanes and define positivity by $\alpha(H_0)>0$. Write $\n_+$ and $\n_-$ for the sums of the corresponding positive and negative root spaces, and $\mathfrak k$ for the fixed points of $\vartheta$. Each real root space is one-dimensional. The involution exchanges opposite spaces. Thus
\[
       \dim\mathfrak k=\dim\n_+=\dim\n_-=p .
\]

Use the inner product $-\kappa(u,\vartheta v)$ on $\g$ for the Killing form $\kappa$. By invariance the adjoint of $\ad u$ is $-\ad(\vartheta u)$. The operators from $\mathfrak k$ are therefore skew, and those from $\al$ are commuting self-adjoint operators. Take an orthonormal simultaneous eigenbasis ordered by decreasing eigenvalue of $\ad H_0$. A positive root vector acts by bracket strictly increasing the eigenvalue when the result is nonzero. Thus the operators from $\n_+$ are strictly upper triangular, and those from $\n_-$ strictly lower triangular. Ties in the ordering cause no ambiguity because the changes of eigenvalue are strict.

Define on $\al\oplus\n_-$ the functional
\[
            \xi(u)=\sum_{j=1}^{d-1}\sum_{i=1}^j(\ad u)_{ii}.
\]
It kills brackets in that algebra since the commutator of lower triangular matrices has zero diagonal. It is nonzero on $H_0$. Indeed the ordered list of its adjoint eigenvalues has sum zero, is nonconstant, and every proper prefix has positive sum. For the last claim the average of the initial segment is strictly larger than that of the remaining segment, as follows by comparing every pair of entries across the cut.

Take small exponential patches in $\mathfrak k$, $\n_+$ and $\ker\xi\subset\al\oplus\n_-$. Their adjoint images lie in the matrix groups of Lemma~\ref{lem:tri}, using $\log\chi(\Ad_{\exp u})=\xi(u)$ on the last algebra. These groups contain the corresponding right quotients. Thus any collision makes all adjoint quotients trivial. Since $\ad$ is injective for a semisimple algebra, the adjoint group map is injective on a sufficiently small identity neighbourhood by the constant rank theorem. This proves the TPP for the patches. Their dimensions sum to $3p+r-1$.
\end{proof}

The distinction between a local subgroup patch and a subgroup of $G$ is significant here. If a global subgroup acquires extra central elements on lifting through a covering, the argument in the adjoint group alone cannot detect all collisions. Proposition~\ref{prop:sl} avoids this issue directly.

\section{Products, real forms and stable dimension}\label{s:powers}

\subsection{Products of Lie algebras}

Write
\[
                         \epsilon(\g)=P-K\in\{0,1\}.
\]
It equals one exactly when every regular covector annihilates its radical, with the abelian case giving zero. The invariants have different addition laws.

\begin{proposition}\label{prop:sum}
For positive-dimensional real Lie algebras $\g_1,\g_2$ one has
\begin{align*}
 P(\g_1\oplus\g_2)&=P(\g_1)+P(\g_2),\\
 \epsilon(\g_1\oplus\g_2)&=\epsilon(\g_1)\epsilon(\g_2).
\end{align*}
In particular the second invariant is unchanged by taking positive direct powers.
\end{proposition}
\begin{proof}
The bracket matrix at a pair of covectors is block diagonal with the two individual bracket matrices. Maximal rank occurs exactly at pairs of regular covectors, and the radical is the direct sum of the two radicals. The pair annihilates the radical precisely when both components do so. If one factor is abelian the component there can be chosen nonzero and the same reasoning applies.
\end{proof}

The product of two optimal triples is a TPP triple in the product group, so the maximum is superadditive. The amount by which a joint construction can do better is determined exactly.

\begin{corollary}\label{cor:saving}
For two positive-dimensional groups $G_1,G_2$,
\[
 0\le \sm(G_1\times G_2)-\sm(G_1)-\sm(G_2)\le2 .
\]
If both $K_i\ge1$ the difference is one when $\epsilon_1=\epsilon_2=0$, and two otherwise.
\end{corollary}
\begin{proof}
Put $P_i=P(\g_i)$ and $\epsilon_i=\epsilon(\g_i)$. The difference is
\[
 (P_1+P_2-1-\epsilon_1\epsilon_2)_+
           -(P_1-1-\epsilon_1)_+-(P_2-1-\epsilon_2)_+ .
\]
If the first term is zero, superadditivity finishes the proof. Otherwise replacing the two subtracted positive parts by their arguments gives an upper bound
$1+\epsilon_1+\epsilon_2-\epsilon_1\epsilon_2$. This is at most two, and equality with this expression holds when $K_i\ge1$.
\end{proof}

For example the maximum for $\SL(2,\R)$ is three, whereas for the product of two copies it is seven. Two Frobenius groups each of dimension four have individual maxima four, and their product has maximum ten. Thus both improvements in Corollary~\ref{cor:saving} occur. In contrast, adjoining a one-dimensional central factor to an algebra with $K=P$ simply increases the maximum by one.

\subsection{Stable values}

Let $i=\ind\g=d-2P$. Proposition~\ref{prop:sum} gives for every positive integer $m$
\begin{equation}\label{eq:stable}
 \sm(G^m)=md+(mP-1-\epsilon)_+,\qquad
 \lim_{m\to\infty}\frac{\sm(G^m)}m=d+P=\frac{3d-i}{2}.
\end{equation}
The loss from the linear limit is at most two for all $m$. The stable maximum remembers only the index. For $P\ge2$ the one-copy maximum also distinguishes the two possible values of $\epsilon$.

\begin{theorem}\label{th:power}
Let $r$ be the real Cartan dimension. Then
\begin{equation}\label{eq:power}
 \inf_{m\ge1}\om(G^m)=\lim_{m\to\infty}\om(G^m)=
 \begin{cases}
        6r/(3r-i)&3r>i,\\
        +\infty&3r\le i .
 \end{cases}
\end{equation}
The limit of the dimension pseudo-exponents is $6d/(3d-i)$.
\end{theorem}
\begin{proof}
A direct sum of Cartan subalgebras is nilpotent and self-normalizing, so the Cartan dimension is additive \cite{jacobson}. The quantity $\sm(G^m)/m$ is nondecreasing in $m$ by \eqref{eq:stable}. The largest denominator in \eqref{eq:lieexp} after division by $m$ increases weakly to
\[
              \frac{3d-i}{6}-\frac{d-r}{2}
                   =\frac{3r-i}{6}.
\]
For a nonpositive limit no positive denominator is possible. Otherwise eventual positivity and monotonicity give \eqref{eq:power}. The pseudo-exponent follows directly from \eqref{eq:stable}.
\end{proof}

For a nonabelian reductive algebra $i=r$. Thus a fixed reductive group may have infinite Lie exponent, but the infimum over its powers is three. For a Frobenius algebra the limit is two. These conclusions use the freedom to choose a joint triple in the direct power, rather than insisting on products of individual triples.

\subsection{Real forms and changes of bracket}

\begin{proposition}\label{prop:forms}
Real forms of the same complex Lie algebra have equal $d,P,K$ and $\sm$. In a fixed real vector space, as the bracket varies in the variety of Lie brackets, the conditions $\sm\ge s$ are Zariski open for each integer $s$.
\end{proposition}
\begin{proof}
For a fixed bracket the minors of $B_\la$ and the coefficients of $\la\wedge B_\la^j$ in a real basis are polynomials in the components of $\la$. A polynomial with real coefficients vanishes at every real argument exactly when it is the zero polynomial, equivalently when it vanishes at every complex argument. This gives equality of the maxima with the corresponding algebraic ranks after complexification. Isomorphism of complexifications proves the first assertion.

For fixed dimension consider the coefficients of these same polynomials as functions of the structure constants. They are polynomial, including after restricting to the equations of skew symmetry and Jacobi. Existence of a covector giving $\la\wedge B_\la^j\ne0$ is the nonvanishing of at least one of the finitely many coefficients. This proves openness for $K\ge j$ and hence for $\sm\ge s$ by \eqref{eq:main}.
\end{proof}

In particular if a sequence of isomorphic brackets converges to a limiting bracket on the same space, the maximum cannot increase at the limit. It can drop by an arbitrarily large amount. Multiply the bracket of the $(2n+1)$-dimensional Heisenberg algebra by a real scalar tending to zero. Every nonzero rescaling is isomorphic to the original, and the limit is abelian. The drop is $n-1$.

The use of complexification here is purely algebraic. In the local construction the definite quadratic form on a real relation space is essential. Equality of the polynomial ranks under scalar extension does not assert the analogous extremal theorem for holomorphic submanifolds.

\section{Nilpotent and solvable examples}\label{s:examples}

For a nonzero nilpotent Lie algebra the Cartan subalgebra is the whole algebra, and the center is nonzero. Thus $r=d$ and $K=P$. Consequently the Lie exponent and the dimension pseudo-exponent agree in this case. If $P\ge1$ they are
\begin{equation}\label{eq:nil}
                       \frac{6d}{3d-\ind\g-2}.
\end{equation}
The center forces $\ind\g\ge1$, with equality exactly when a regular covector gives a contact form in this nilpotent setting. This follows from Lemma~\ref{lem:radial} since a nonzero central direction can be detected by a regular covector.

\subsection{Global linear models for two-step groups}

A smooth maximum in a small chart need not come from subgroups. For two-step nilpotent groups one can nevertheless take the maximizing sets to be entire linear subspaces in exponential coordinates. The following extension of the Heisenberg construction exploits the fact that all corrections in the product law are central.

\begin{theorem}\label{th:twostep}
Suppose $G$ is connected, simply connected and nilpotent of class at most two. Every optimal dimension vector in Corollary~\ref{th:format} can be attained by closed embedded submanifolds of the form $\exp L_i$ for vector subspaces $L_i\subseteq\g$.
\end{theorem}
\begin{proof}
Write $\mathfrak z$ for the center. The exponential map is a global diffeomorphism and multiplication in its coordinates is
\[
                       x*y=x+y+\tfrac12[x,y]
\]
by the nilpotent group theorem and the terminating Baker--Campbell--Hausdorff formula \cite{cg,hall}. If $n_1+n_2+n_3=d$, assign the vectors of a basis adapted to $\mathfrak z$ to three disjoint blocks of the prescribed sizes, and let $L_i$ be their spans. In a collision the sum of the three linear differences is zero modulo $\mathfrak z$. By the adapted basis each difference is itself central. It then commutes with its corresponding reference endpoint, so the bracket in its right quotient is zero. All three differences are therefore zero because the total sum is direct. This settles every case with $K\le1$.

Now assume $K=P\ge2$ and choose a regular $\la$ nonzero on $\mathfrak z$. Put $R=R_\la$ and choose a complement $U$ to $R$ in $\g$ contained in $\ker\la$. This is possible since $\la(R)\ne0$. On $U$ take symplectic coordinates $(x,y)\in\R^P\oplus\R^P$ for $B_\la$, with
\[
           B_\la((x,y),(x',y'))=x\cdot y'-x'\cdot y .
\]
Split $R\cap\ker\la=W_1\oplus W_2\oplus W_3$ into the required dimensions $a_i$ by partitioning a basis adapted to $\mathfrak z\cap\ker\la$. Define
\[
 \begin{aligned}
 L_1&=\{(b,0):b\in\R^P\}\oplus W_1,\\
 L_2&=\{(0,b):b\in\R^P\}\oplus W_2,\\
 L_3&=\{(b,b):b\in\R^P\}\oplus W_3.
 \end{aligned}
\]
Within each $L_i$ the form $B_\la$ vanishes. Let $x_i,y_i\in L_i$ be endpoints of a collision and set $w_i=x_i-y_i$. Then
\[
 A_i=\log(\exp(x_i)\exp(-y_i))=w_i-\tfrac12[x_i,y_i],
                     \qquad \la(A_i)=0 .
\]
Since the corrections lie in $\mathfrak z\subseteq R$, the $U$ components of the $w_i$ sum to zero. They have the form $(-b,0),(0,-b),(b,b)$. Applying $\la$ to the logarithm of the product gives
\[
          0=\tfrac12\sum_{i<j}B_\la(w_i,w_j)=\tfrac12\|b\|^2 .
\]
Hence $w_i\in W_i$. Their sum is central, so the basis adapted to $\mathfrak z\cap\ker\la$ forces each $w_i$ to be central. The same final argument as before gives $w_i=0$ for all $i$. The $L_i$ are closed linear subspaces, so their exponentials are closed embedded submanifolds.
\end{proof}

In the last proof $[L_i,L_i]$ need only be killed by $\la$. It can be a nonzero central space outside $W_i$. This is why the conclusion is phrased for submanifolds. The next example has actual subgroups.

\subsection{Heisenberg groups}

For $n\ge1$ take $H_n=\R^n\times\R^n\times\R$ with multiplication
\[
   (x,y,t)(u,v,s)=(x+u,y+v,t+s+2u\cdot y).
\]
The bilinear central correction makes the law associative. The commutator has last coordinate $2(u\cdot y-x\cdot v)$, so the last coordinate axis is both the center and the derived subgroup. Its dual functional has rank $2n$ on its kernel. Thus $P=K=n$, $d=2n+1$, and
\[
                    \sm(H_n)=3n,\qquad \om(H_n)=2+1/n .
\]
The lower example is exactly \cite[Proposition 7.1 and Corollary 7.2]{cu}. In these coordinates put
\begin{align*}
 X&=\{(x,0,0):x\in\R^n\},\\
 Y&=\{(0,y,0):y\in\R^n\},\\
 Z&=\{(z,z,\|z\|^2):z\in\R^n\}.
\end{align*}
They are subgroups, since the correction in the product on $Z$ gives the cross term in the squared norm. The last coordinate is zero throughout $XY$, so $XY\cap Z=\{1\}$ and $X\cap Y=\{1\}$. This proves the TPP. Lemma~\ref{lem:pack} alone already bounds the sum by $3n$ in this dimension when all three dimensions are positive.

\begin{remark}
For $n\ge2$ these examples also show why real and complex submanifold questions differ. Over $\C$ the complex bilinear extension of $z\cdot z$ has nontrivial isotropic vectors. The same formula then gives a nonidentity point of $XY\cap Z$.
\end{remark}

\subsection{A centerless family}

Consider the automorphisms
\[
                   \rho_a(x,y,t)=(x,e^a y,e^a t)
\]
of $H_n$, and let $G_n=H_n\rtimes_\rho\R$. The multiplication law verifies that the central correction scales by $e^a$ as required. This is a connected solvable group with trivial center. Indeed a central element acts trivially on $H_n/[H_n,H_n]$. The induced dilation on the second coordinate forces $a=0$. The element must then be in the last coordinate axis and be fixed under all dilations, forcing it to be the identity.

Let $D$ be the infinitesimal dilation, and let $T$ be the last central generator of the Heisenberg algebra. Write $X_i,Y_i$ for the coordinate generators of its first and second spaces. The additional brackets are
\[
            [D,X_i]=0,\quad [D,Y_i]=Y_i,\quad [D,T]=T .
\]
The functional taking value one on $T$ and zero on the other displayed generators pairs $D$ with $T$ and the $X_i$ with the corresponding $Y_i$ nondegenerately. Thus the extended Lie algebra is Frobenius, giving
\[
                  d=2n+2,\quad P=n+1,\quad K=n.
\]
The span of $D,X_1,\ldots,X_n$ is abelian and self-normalizing. To see the second assertion, bracket a normalizing element with $D$. Its $Y$ and $T$ components must vanish. This gives $r=n+1$ and hence
\begin{equation}\label{eq:dil}
          \sm(G_n)=3n+1,\qquad
          \om(G_n)=\frac{6(n+1)}{3n-1}.
\end{equation}
In particular the exponents are strictly below three for $n\ge4$ and tend to two. They are attained by the subgroups $X\rtimes\R,Y,Z$, using the preceding notation. In any TPP equation the dilation coordinate of the first quotient must vanish because it is the only such coordinate. This reduces the equation to the one on $H_n$.

\subsection{Three affine factors and the loss of a dimension}

Let $A$ be the group of maps $x\mapsto ax+b$ of the real line with $a>0$. Its Lie algebra has a basis $D,T$ with $[D,T]=T$. The functional dual to $T$ shows that $A$ is Frobenius. In $A^m$ any covector nonzero on each translation generator is regular, and its radical is zero. Thus
\[
         P=m,\quad K=m-1,\quad
         \sm(A^m)=2m+(m-2)_+ .
\]
For $m=3$ each maximizing triple has a permutation of the dimensions $(2,2,3)$. In contrast $H_2\times\R$ has dimension six and $P=2$ but the same maximum seven. These cases illustrate respectively the loss from the full rank bound and the absence of such a loss.

For $m\ge2$ the Cartan subalgebra of $A^m$ has dimension $m$, since the span of the dilations is abelian and self-normalizing. Whenever $3m-2$ is the maximum the Lie exponent is
\[
       \frac{m}{(3m-2)/3-m/2}=\frac{6m}{3m-4}.
\]
Consequently even positive powers of a single two-dimensional centerless group suffice to approach two.

\subsection{The unrestricted implication for multiplication}

Let $\omega$ denote the usual exponent of matrix multiplication over $\C$ \cite{burg}. The inequality $\omega\ge2$ follows, for example, from the $n^2$ independent coordinate bilinear forms of the output, using the standard bilinear formulation of the exponent.

\begin{corollary}\label{cor:omega}
The assertion $\omega\le\om(G)$ for every positive-dimensional real Lie group in the sense of \cite[Question 4.2]{bcgpu} is equivalent to $\omega=2$. The same equivalence holds if the quantifier is restricted to connected centerless solvable groups.
\end{corollary}
\begin{proof}
The asserted upper bound for all such solvable groups gives $\omega\le2$ by \eqref{eq:dil}, proving one direction. Conversely Lemma~\ref{lem:pack} gives $S\le3d/2$, so a positive denominator in \eqref{eq:lieexp} is at most $r/2$. Thus $\om(G)\ge2$ in every case, proving the converse.
\end{proof}

This is a logical comparison. The smooth theorem gives no reason to infer the hypothesis of the corollary. To illustrate the distinction, take a finite grid of mesh $1/N$ inside each of the patches from Theorem~\ref{th:local}. The result is a finite TPP triple of cardinalities of order $N^{n_i}$ in an infinite group. Every nontrivial triple of quotients has product at distance at least a constant times $N^{-2}$ from the identity in a fixed local metric. This separates the identity from that finite list of products, but places no upper bound on the representation cost of interpolating the separating functions required by \cite[Theorem A]{finite}.

\section{Further consequences and comparisons}\label{s:further}

\subsection{When are the pair bounds sharp?}

For $d\ge5$ put $U_d=\lfloor3(d-1)/2\rfloor$. This exceeds $d$ and is the largest integer allowed by the three strict pair inequalities. Theorem~\ref{th:main} gives a characterization without an optimization over submanifolds.

\begin{corollary}\label{cor:packsharp}
For odd $d=2m+1\ge5$, the value $U_d$ occurs if and only if $\g$ has a contact functional, meaning a $\la$ with $\la\wedge B_\la^m\ne0$. For even $d=2m+2\ge6$ the value $U_d$ occurs if and only if $\g$ is Frobenius or has index two and some regular $\la$ with $\la(R_\la)\ne0$.
\end{corollary}
\begin{proof}
In the odd case $U_d=3m$ requires $K=m$. In the even case $U_d=3m+1$ again requires $K=m$, and $P$ can equal $m$ or $m+1$. The first possibility requires index two and $K=P$. The second is precisely the Frobenius case and has $K=P-1$. Apply Lemma~\ref{lem:radial}.
\end{proof}

In odd dimension the optimal triple at the packing bound must be balanced, with dimensions $(m,m,m)$. In even dimension there is a single extra direction to distribute. The odd condition is the usual invariant contact condition \cite{geiges,gozeremm,yak}. Index one alone specifies the rank on the whole algebra. The extra test on the radical is what detects the contact condition.

\subsection{A second proof in odd dimension}

There is an elementary way to see the necessity in the odd case that avoids the incidence space. It is useful for identifying what fails in lower-dimensional packings.

\begin{proposition}\label{prop:odd}
If three $m$-dimensional patches have the TPP in dimension $2m+1$, with $m\ge2$, they are locally horizontal for a common right-invariant contact form on a nonempty product neighbourhood.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:pair} with $h=0$ to choose a product of immersion points. Any two tangent planes in right coordinates span a hyperplane. The sum of all three must be proper by Lemma~\ref{lem:codim}, since $3m>2m+1$. Hence the spans of the three pairs coincide for every triple. Varying one point at a time leaves the common hyperplane unchanged because the other two planes already span it. Call this fixed space $L=\ker\la$.

All three patches are horizontal for the corresponding invariant form and hence their right-translated tangent planes are isotropic for $B_\la$ on $L$. If this form has radical $W$ of dimension $2a$, each plane intersects $W$ in dimension at least $a$, by projection to the symplectic quotient of dimension $2m-2a$. Pairwise disjointness forces equality for all three intersections.

The space $W=\{u\in L:[u,L]\subseteq L\}$ is a subalgebra. For two such elements their bracket lies in $L$ and preserves $L$ under bracket by Jacobi. In a Frobenius chart for the right translates of $W$, projection onto the transverse coordinates has constant rank $m-a$ on each patch by the preceding calculation. A level slice in each patch therefore has dimension $a$. Right translating these slices by the inverse of their respective base points preserves the TPP and gives three patches in the connected immersed subgroup of dimension $2a$. If $a>0$, two of these dimensions sum to $2a$ while the third is positive, contradicting Lemma~\ref{lem:pack}. Thus $a=0$.
\end{proof}

The argument uses that \emph{each pair} spans the entire hyperplane. If the total excess is below the pair bound, different choices of the third point may give different hyperplanes through a fixed pair. This is the precise obstacle addressed by the shared parameters in the main proof.

\subsection{Real analytic patches and finite differentiability}

The proof has used smooth manifolds to avoid tracking regularity at each change of variables. We record a finite bound on the regularity actually needed. We also explain the distinction between the real analytic and holomorphic versions of the problem.

\begin{proposition}\label{prop:regularity}
The dimension formula and the list of maximizing formats are unchanged if one allows $C^{d+2}$ submanifolds. They are also unchanged if one requires real analytic submanifolds in the natural real analytic Lie group structure.
\end{proposition}
\begin{proof}
For the upper bound run the induction on cyclic families with maps of class $C^{d+2}$ in dimension $d$. In dimension zero the argument uses only continuity. In positive dimension write $s=d+2\ge3$. The pair maps are $C^s$ and their differentials are $C^{s-1}$. On a constant rank patch all the $U_i$ and the annihilator bundle thus have class $C^{s-1}$. The two projections of the incidence space and the maps $\mu_i$ in its charts have that regularity. Their tangent bundles and the spaces constructed by taking kernels and images of their differentials have at least class $C^{s-2}$. In particular the exterior derivative calculation is available, the radical sections used in Lemma~\ref{lem:smaller} may be differentiated, and constant rank charts for the projections and momenta are of class $C^{s-1}$.

The functions in Lemma~\ref{lem:product} are restrictions of affine functions or coordinates on the projected level, so the new parametrizations are $C^{s-1}$ by inversion. The transport identity requires just one derivative of a local diffeomorphism. The final subgroup chart is smooth, and \eqref{eq:recenter} gives $C^{s-1}$ maps into it. Since $d'<d$ we have $s-1\ge d'+2$. This verifies that the inductive regularity requirement is preserved. For the equality argument, all pair maps of momenta are taken on the same incidence manifold. Their constant rank charts have class at least $C^2$, sufficient for the curve and implicit function arguments. Lemma~\ref{lem:pack} required only $C^1$. This proves the claimed upper bound. We make no assertion of optimal regularity.

For attainment use real analytic exponential coordinates and local multiplication \cite{hall,knapp}. In Lemma~\ref{lem:pfaff} the form is now real analytic. The characteristic distribution has real analytic frames by solving linear systems of constant rank. To obtain analytic leaf coordinates take an analytic transversal and successively flow along a basis of those fields for small times. Involutivity makes the parameter derivatives span the distribution, since each such flow preserves it. The resulting map is an analytic chart by the analytic inverse function theorem. The contact deformation in the proof of that lemma solves a nonsingular linear system with analytic coefficients and then an ordinary differential equation. Its time-one map is analytic near zero by analytic dependence, using finitely many time intervals along the stationary solution \cite{arnold}. Thus the coordinate change and the three discs in \eqref{eq:discs} are analytic. Proposition~\ref{prop:linear} already uses analytic patches.
\end{proof}

\begin{corollary}
The same maximum holds for nonempty subanalytic subsets of $G$ measured by real dimension. The maximizing sets may be taken compact and semianalytic in an identity chart.
\end{corollary}
\begin{proof}
Each nonempty subanalytic set contains a smooth submanifold patch of its dimension, by the local dimension theory of subanalytic sets \cite{bm}. The TPP passes to subsets. Conversely take small parameter balls with their closures inside the discs of Proposition~\ref{prop:regularity}. Each image of a closed ball is semianalytic in the local chart by the displayed graph equations, or by using the linear equations in exponential coordinates for the case $K\le1$. It is compact and has the required dimension.
\end{proof}

\subsection{Holomorphic triples}

For comparison let $G$ now be a complex Lie group of complex dimension $D$. We keep right quotients but require complex submanifolds and use complex dimensions.

\begin{proposition}\label{prop:hol}
The maximum sum of complex dimensions for holomorphic TPP triples is $D$.
\end{proposition}
\begin{proof}
Take base points $y_i$ in the three submanifolds. The holomorphic map
\[
             (x_1,x_2,x_3)\longmapsto
                x_1y_1^{-1}x_2y_2^{-1}x_3y_3^{-1}
\]
has an isolated point of its identity fibre at the base tuple. In local coordinates the fibre is defined by $D$ holomorphic equations in $\sum_i\dim_\C X_i$ variables. By the local dimension theorem for analytic sets \cite{chirka} its dimension is at least $\sum_i\dim_\C X_i-D$. Thus the sum is at most $D$, and one open patch and two points attain it.
\end{proof}

This is the analytic counterpart of the algebraic dimension argument of \cite[Theorem 4.7]{bcgpu}. For $G=\SL(2,\C)$ the complex maximum is three, whereas the real smooth maximum is seven. The two real dimensions per holomorphic coordinate would give just six. The missing real direction can be supplied by a definite quadratic obstruction, which has no analogous isolated complex zero in several variables.

\subsection{What the common covector detects}

The condition $K\ge j$ can be tested by a single collection of alternating tensors. For $j\ge1$ define the symmetric multilinear map on $(\g^*)^{j+1}$ by
\[
    \mathcal P_j(\la_0,\ldots,\la_j)=
       \frac{1}{j+1}\sum_{a=0}^j
        \la_a\wedge\bigwedge_{b\ne a}B_{\la_b}.
\]
The factors of degree two commute under exterior product. On the diagonal the value is $\la\wedge B_\la^j$. By polarization over the reals the map is nonzero exactly when that diagonal polynomial is nonzero. Theorem~\ref{th:main} therefore gives for every integer $a\ge1$ the criterion
\begin{equation}\label{eq:wedgecriterion}
              \sm(G)\ge d+a\quad\Longleftrightarrow\quad
                             \mathcal P_{a+1}\ne0 .
\end{equation}
In particular excess one depends on a five-form with a cubic dependence on the covector. This criterion also clarifies the role of changing the algebra by a central summand. In the algebra of the affine product $A^2$, all five-forms vanish for dimensional reasons. On adjoining one central direction, extend a Frobenius functional by value one on the new generator. The wedge in \eqref{eq:wedgecriterion} for $a=1$ is nonzero on that generator and the old four-dimensional algebra. Thus the maximum goes from four to six on adding a single ambient dimension.

\section{Questions about extremizers}\label{s:questions}

The dimension formula leaves a geometric classification problem. Even in cases with one optimal dimension vector the examples need not carry an evident common subgroup structure. We give two more local tests that delimit this question.

\subsection{A sign constraint for horizontal triples}

Fix a right-invariant form with value $\la$ and suppose three horizontal patches have translated tangents $U_i$ at a tuple, with $U_1+U_2+U_3=\ker\la$. Consider the relation space
\[
 \mathcal W=\{(u_1,u_2,u_3)\in U_1\oplus U_2\oplus U_3:
                                      u_1+u_2+u_3=0\}
\]
where the direct sum denotes labelled vectors. Define the quadratic form
\[
                        Q(u)=B_\la(u_1,u_2)
                     \quad\text{on }\mathcal W .
\]
The construction in Section~\ref{s:local} chose this form to be definite. In general both signs together are prohibited.

\begin{proposition}\label{prop:sign}
At such a tuple of a horizontal TPP triple, $Q$ is semidefinite. If it is definite, smaller neighbourhoods of the tuple satisfy the quadratic lower bound \eqref{eq:quant}.
\end{proposition}
\begin{proof}
For necessity fix the three reference endpoints and use coordinates for the three increments, identifying their tangent spaces with the $U_i$. Take the logarithm of the ordered product as a map $\Psi$ into $\g$. Its derivative at zero is addition onto $\ker\la$. Fix a projection onto that hyperplane. The implicit function theorem gives the local zero set of the projected $\Psi$ as a graph over $\mathcal W$ with complementary coordinate $O(\|w\|^2)$. Write the graph map as $w\mapsto w+\psi(w)$.

By Lemma~\ref{lem:cubic} the linear sum of the three logarithms has $\la$ component of order at least three. In the bracket terms the correction $\psi$ affects terms only from degree three onwards. Thus
\[
                 \la\big(\Psi(w+\psi(w))\big)
                    =\tfrac12 Q(w)+O(\|w\|^3).
\]
If $Q$ takes both signs, $\dim\mathcal W\ge2$. On every sufficiently small sphere in $\mathcal W$ the displayed scalar function then takes both signs and hence vanishes somewhere by connectedness. Its projected component already vanishes there, so $\Psi=0$ at a nonzero increment. This contradicts the TPP.

Conversely suppose a uniform inequality fails on all smaller neighbourhoods. As in the proof of Theorem~\ref{th:local}, normalized increments for products of size $o(\rho^2)$ give a nonzero limiting tuple in $\mathcal W$. Applying $\la$ and using horizontality at both moving endpoints gives $Q=0$ on that tuple. This contradicts definiteness.
\end{proof}

For the contact case at equality, the test has a particularly simple form.

\begin{corollary}\label{cor:contactsign}
Suppose $d=2m+1$, $m\ge2$, and $S=3m$. On the regular product patches of Proposition~\ref{prop:odd} the form $Q$ is definite and the uniform quadratic estimate holds locally.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:pair} and horizontality the three planes are pairwise transverse Lagrangians in the symplectic vector space $\ker\la$. Relative to the first two, the third is the graph of an invertible map $T:U_1\to U_2$. Lagrangianity means
\[
                       B_\la(x,Ty)=B_\la(y,Tx)
\]
for $x,y\in U_1$. This symmetric pairing is nonsingular by invertibility and the perfect pairing of the first two Lagrangians. On the relation $(-x,-Tx,x+Tx)$ the form $Q$ equals $B_\la(x,Tx)$. A nonsingular semidefinite form is definite. Apply Proposition~\ref{prop:sign}.
\end{proof}

\subsection{Remaining geometric questions}

For a regular supporting covector with index larger than one, Corollary~\ref{cor:equality} allows a nonconstant projective annihilator. It would be useful to determine when extremizers with nonconstant annihilator actually exist and whether every extremizer still has a quadratic estimate on a dense open set. The two-plane argument just given cannot be applied after quotienting by a radical without proving transversality of the projected planes.

Another question is to characterize the real Lie groups in which whole closed Lie subgroups attain the smooth maximum. The triangular and Heisenberg examples do this in particular cases. A global subgroup problem must keep track of topology, because the proof of local attainment only uses an arbitrarily small neighbourhood. Finally, one can ask how much differentiability is required for the upper bound. The inventory in Proposition~\ref{prop:regularity} allows one derivative per descent. It does not show that such losses are necessary.

\section*{Provenance}
\addcontentsline{toc}{section}{Provenance}
AI systems developed the arguments, drafted the text and assisted with literature searches and mathematical review under human direction. No human authorship, independent expert verification or formal proof is claimed.

\end{document}